\documentclass[reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,xcolor,tikz}
\renewcommand{\S}{\ensuremath{\mathsection}}

\usepackage[expansion=false]{microtype}
\usepackage{hyperref}
\hypersetup{colorlinks=true,allcolors=blue!50!black,
 pdfauthor={Ilyas Bayramov and Nikolay Bogachev},
  pdftitle={Affine periods, rigidity and character varieties in genus four}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\OO}{\mathcal O}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\Aff}{\operatorname{Aff}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\cR}{\mathcal R}
\newcommand{\cS}{\mathcal S}
\newcommand{\lead}[1]{\par\smallskip\noindent\emph{#1.}\enspace}
\allowdisplaybreaks
\title[Character varieties in genus four]{Affine periods, rigidity and character varieties in genus four}
\author{Ilyas Bayramov}
\address[Ilyas Bayramov]{Higher School of Economics, Moscow, Russia}

\author{Nikolay Bogachev}
\address[Nikolay Bogachev]{University of Toronto Scarborough, Toronto, ON, Canada}

\date{December 17, 2026}

\begin{document}

\begin{abstract}
Let $N$ be the kernel of the linear part of Yang's affine representation of the mapping class group of a closed surface of genus four. We prove that $[N,N]$ is finitely generated and construct two $162$-dimensional components of character varieties, one for the closed surface and one for the surface with a marked point. In the pointed case the restriction to the surface group is constant and has infinite image. Using primitive cohomology of five-sheeted covers and finite tensor factors, we construct nonunitarizable surface representations of unbounded rank with finite mapping class group orbit and no invariant infinitesimal deformations with fixed determinant. In arbitrary rank we prove unitarizability for irreducible finite-orbit representations with scalar holonomy along a curve separating the surface into two genus-two pieces. We also study degree-nine homology of abelian covers and fixed characters in genus three.
\end{abstract}

\maketitle

\section{Introduction}

Let $C$ be a closed oriented surface of genus four and let $G$ and $G_*$ denote its mapping class groups without and with one marked point. In the Birman exact sequence
$$
 1\longrightarrow \Pi=\pi_1(C)\longrightarrow G_*
 \stackrel{p}{\longrightarrow}G\longrightarrow 1,
$$
we identify $\Pi$ with the point-pushing subgroup. For a finitely generated group $A$ write $X_r(A)$ for the reduced affine variety of semisimple complex characters of degree $r$, that is, the quotient of $\operatorname{Hom}(A,\mathrm{GL}_r(\C))$ by conjugation in the sense of geometric invariant theory.

A nonzero additive character on a subgroup of finite index gives a family of representations of the ambient group by exponentiation and induction. This observation underlies the argument of Litt \cite[argument following Remark~6.1.3]{Litt} relating rigidity to the virtual first Betti number. In genus three Kim and Wan \cite{KW} constructed a family of irreducible representations with nonconstant character. In genus four Yang's affine action \cite{YangFour,Yang} supplies many independent characters on a single normal subgroup. We ask whether the resulting family accounts for all deformations of its general member. We also ask whether the same phenomenon can occur for a representation of $G_*$ with prescribed infinite point-pushing image.

Write $(R_Y,b)$ for Yang's affine representation, with the convention $b(gh)=b(g)+R_Y(g)b(h)$. Set
$$
 N=\ker R_Y,\qquad Q=G/N,\qquad \Lambda=b(N),\qquad
 T=\Hom(\Lambda,\C^\times).
$$
Then $\Lambda$ is a free abelian group of rank $162$. The conjugation action induces a faithful action of $Q$ on $\Lambda$. Put $d=|Q|$ and $D_0=28\,560\,000\,000$. For $t\in T$ put $U_t=\Ind_N^G(t\circ b|_N)$. We describe the geometric representation $\cR$ of degree $D_0$ just below.

\begin{theorem}\label{intro:components}
The maps $t\mapsto [U_t]$ and $t\mapsto [\cR\otimes p^*U_t]$ induce isomorphisms of $T/Q$ onto irreducible components of $X_d(G)$ and $X_{D_0d}(G_*)$, respectively. On a dense open subset the representations are irreducible, the points are smooth in the ambient character varieties, and all infinitesimal deformations modulo conjugacy come from varying $t$. The restriction of the second family to $\Pi$ is constant and has infinite image.
\end{theorem}

The two parts of the proof concern different coefficients. A finiteness theorem eliminates the terms in the tangent space coming from pairs of distinct inducing characters. The diagonal term for $U_t$ is $H^1(N,\C)$. For the second family it is $H^1(p^{-1}N,\End\cR)$, where the action on the endomorphism space is by conjugation. Its calculation requires a vanishing theorem on the universal curve.

\begin{theorem}\label{intro:bns}
Every subgroup between $[N,N]$ and $N$ is finitely generated. For every fixed finite-dimensional complex $N$-module $E$, only finitely many characters $t\in T$ satisfy
$$
 H^1(N,E\otimes (t\circ b|_N))\ne0 .
$$
\end{theorem}

For the geometric representation, let $\cS$ consist of the surjections $\Pi\to\F_5^\times$. For each $\chi\in\cS$, take all connected covers of degree five with full affine monodromy, branched only at the marked point with local monodromy a nonzero translation, and with linear character $\chi$. The character factors through the closed surface group because a translation has trivial linear part. For a cover the primitive cohomology is the kernel of trace to $H^1(C,\C)$. Denote the sum of these kernels over the covers with character $\chi$ by $R_\chi$. The action of $G_*$ permutes the blocks and acts on
$$
 \cR=\bigoplus_{\chi\in\cS}R_\chi .
$$
Write $G_\chi\le G$ for the stabilizer of $\chi$.

\begin{theorem}\label{main}
The representation $\cR$ is irreducible, nonunitary and of dimension $D_0$. For every finite-index subgroup $\Gamma\le G$,
\begin{align}
 H^1(\Pi,\End\cR)^\Gamma&=0,\label{fiber}\\
 H^1(p^{-1}\Gamma,\End\cR)&\cong
 \bigoplus_{\chi\in\Gamma\backslash\cS} H^1(\Gamma\cap G_\chi,\C).\label{level}
\end{align}
Here the sum uses orbit representatives. In particular $H^1(G_*,\End\cR)=0$.
\end{theorem}

For fixed $\chi$, the representation $R_\chi$ of $\Pi$ is irreducible and nonunitarizable of rank $28\cdot 5^6=437\,500$ by Section~\ref{sec:covers}. For every finite-index subgroup $\Gamma\le G_\chi$, the trace-free endomorphisms of $R_\chi$ form a direct summand of $\End\cR$ preserved by $p^{-1}\Gamma$. Thus \eqref{fiber} gives
$$
                    H^1(\Pi,\End_0 R_\chi)^\Gamma=0 .
$$
The proof also treats the mixed summands $\Hom(R_\chi,R_\psi)$ for $\chi\ne\psi$. A single degeneration suffices for all the pairs. The accompanying programs verify the ranks in two coordinate systems. The geometric inputs include the product monodromy theorem of Lawrence and Venkatesh \cite{LV} and the finite-monodromy vanishing in Lemma~\ref{finitevertical}.

\subsection*{Surface characters with finite orbit}
Let $\rho\colon\Pi\to\mathrm{GL}_r(\C)$ be irreducible and suppose its character has finite $G$-orbit. For a finite-index subgroup $\Gamma\le G$ fixing $[\rho]$, put
$$
             W(\rho,\Gamma)=H^1(\Pi,\End_0\rho)^\Gamma .
$$
Here $\End_0\rho$ denotes the trace-free endomorphisms with the conjugation action. The intertwiners for $\rho$ define the action on cohomology without a choice of linear extension of $\rho$. The space $W(\rho,\Gamma)$ records the $\Gamma$-invariant infinitesimal deformations with fixed determinant. In particular, finiteness of the set of fixed characters alone does not imply its vanishing.

\begin{theorem}\label{intro:twistsurface}
Fix $\chi\in\cS$. Let $\eta$ be a finite-image complex representation of $\Pi$ such that $\rho=R_\chi\otimes\eta$ is irreducible. Then $[\rho]$ has finite $G$-orbit and $W(\rho,\Gamma)=0$ for every finite-index subgroup $\Gamma\le G$ fixing $[\rho]$. For every sufficiently large odd $n$ there are such nonunitarizable representations of rank $437\,500(n-1)$.
\end{theorem}

The tensor factor in Theorem~\ref{intro:twistsurface} can be nontrivial on $\Pi$. We also construct cohomologically rigid representations of $G_*$ of unbounded rank in Corollary~\ref{unbounded}, where the multiplicity spaces carry representations of $G_\chi$.

\begin{theorem}\label{intro:scalarcurve}
Let $\rho\colon\Pi\to\mathrm{GL}_r(\C)$ be irreducible with finite $G$-orbit of its character, and let $\Gamma\le G$ be a finite-index subgroup fixing $[\rho]$.
\begin{enumerate}
\item If some field conjugate of $\rho$ is unitarizable, then $W(\rho,\Gamma)=0$.
\item If a simple closed curve $c$ separates $C$ into two surfaces of genus two and $\rho(c)$ is scalar, then $\rho$ is unitarizable and $W(\rho,\Gamma)=0$.
\end{enumerate}
\end{theorem}

A field conjugate is obtained by applying an embedding into $\C$ of a field of definition to the matrices of $\rho$. The identity embedding is allowed. Part~(1) uses the vanishing of $H^0(B,R^1 f_*\mathcal U)$ for finite-rank unitary systems on the universal curve \cite[Corollary~17.4]{PaperII}. Its application to permutation systems in \cite[Theorem~1.4]{PaperII} gives the genus-four Putman--Wieland assertion for unramified covers. In part~(2) the full separating twist allows the adjoint local system to extend over an ordinary smoothing of the node. We use the variation of the attaching points to show that the two components preserve the same Hermitian metric at the node.

\begin{corollary}\label{intro:integralscalar}
Under the hypotheses of Theorem~\ref{intro:scalarcurve}(2), if $\rho$ admits a model over a number field preserving a full lattice over its ring of integers, then $\rho(\Pi)$ is finite.
\end{corollary}

The integrality assertion of Fu \cite[Theorem~1.1]{Fu} supplies this additional hypothesis for finite-orbit characters in genus four. The proof of Theorem~\ref{intro:scalarcurve} is independent of that assertion.

For any complex structure on $C$, let $(E,\theta)$ be the Higgs bundle associated with $\rho$. One consequence of Theorems~\ref{intro:twistsurface} and~\ref{intro:scalarcurve} is that in all the cases they treat, the edge map
$$
 W(\rho,\Gamma)\longrightarrow
 H^0\!\left(C,\operatorname{coker}\bigl(
 \End_0 E\xrightarrow{[\theta,\,\cdot\,]}\End_0 E\otimes K_C
 \bigr)\right)
$$
vanishes, including its contribution supported at points. Here we take the sheaf cokernel, with its torsion. We describe the map in Section~\ref{sec:twistsurface}. Our arguments do not establish the vanishing of $W(\rho,\Gamma)$ for arbitrary irreducible finite-orbit characters.

\subsection*{Structure of the paper}
Section~\ref{sec:level} lists the results from \cite{PaperII} needed for the period lattice. The calculation of $b_1(N\cap G_\chi)$ uses only the symplectic refinement, since $G_\chi$ contains the Torelli group. Section~\ref{sec:fgcomm} proves finite generation by excluding orbifold pencils, and Section~\ref{sec:ind} gives the induction argument. Sections~\ref{sec:covers}--\ref{sec:deg} prove Theorem~\ref{main}. Sections~\ref{sec:twistsurface} and~\ref{sec:scalarcurve} treat finite twists and scalar holonomy, respectively. We then describe deformations of the multiplicity spaces and prove Theorem~\ref{intro:components} in Section~\ref{sec:fam}. Section~\ref{sec:perverse} treats cohomology in degree nine. The appendix gives a related construction for an affine quotient of a genus-three surface group.

\subsection*{Acknowledgements}
We developed many of the main ideas of this paper during the first author's visits to the second author at the University of Toronto in July~2025 and December~2026. We thank the University of Toronto and the Fields Institute for their hospitality and the stimulating atmosphere they provided.

\tableofcontents

\section{The period lattice and the level cover}\label{sec:level}

We specify the results on the covering that will be used below. Here $\zeta=\exp(2\pi i/3)$, $K=\Q(\zeta)$, $V_K=(K^3)^{\otimes4}$ and $V_Y=V_K\otimes_K\C$. Write $G[k]$ for the kernel of the action of $G$ on first homology modulo $k$. The representation in \cite[\S9]{Yang} can be described in a basis $(e_x)_{x\in\F_3^4}$. Its linear image $Q$ contains a normal subgroup $H$ generated on the individual factors by shifts $e_j\mapsto e_{j+1}$ and clocks $e_j\mapsto\zeta^{-j}e_j$. Its centre is $Z=\langle\zeta I\rangle$ and
$$
 H/Z=E\cong H_1(C,\F_3),\qquad Q/H\cong\Sp_8(\F_3).
$$
The first identification carries the commutator pairing to the symplectic pairing up to sign. The second quotient acts in the usual way on $E$. In particular $N\subset G[3]$. The group $H$ acts irreducibly on $V_Y$, since the joint eigenspaces of the clocks are the coordinate lines and the shifts permute them transitively.

For clarity we list the facts we use from \cite{PaperII}. We use $b_Y=b$ when distinguishing the period map from other cocycles.
\begin{enumerate}
\item The periods identify $H_1(N,\Q)$ with $V_K$, considered as a rational vector space. In particular $\Lambda$ identifies with the maximal torsion-free abelian quotient of $N$. For every finite-index subgroup $\Gamma\le G$ containing the Torelli group,
\begin{equation}\label{eq:level-rank}
                b_1(N\cap\Gamma)=162 .
\end{equation}
These are the exact period calculation and its symplectic refinement in \cite[Theorem~4.1, Corollary~6.1 and Proposition~7.1]{PaperII}.
\item Let $Y=\mathcal T_4/N$, where $\mathcal T_4$ is Teichm\"uller space. The level is torsion-free, and $Y$ is a smooth quasi-projective $K(N,1)$. In the equivariant smooth projective compactification $X$ of \cite[Theorem~9.1]{PaperII} the map $H^1(X,\Q)\to H^1(Y,\Q)$ is an isomorphism. The Albanese map of $X$ is quasi-finite on $Y$.
\item For a nonseparating curve $a$ let $T_a$ be the right Dehn twist and $\Stab(a)$ its setwise stabilizer. Then
\begin{equation}\label{eq:stabinput}
 \operatorname{span}_{\Q} b(N\cap\Stab(a))=\ker(I-R_Y(T_a))\subset V_K.
\end{equation}
In a marking with $T_a=d_4$ this kernel is given by the last indices $0,1$, since $d_4$ acts on the last factor by $e_j\mapsto\zeta^{j(j-1)}e_j$. The line spanned by $[a]$ in $E$ is that of the fourth clock. Thus the complexified kernel over $K$ is the sum of two eigenspaces of any lift of $[a]$ to $H$. The computation for $d_4$ is \cite[Proposition~16.1]{PaperII}. The statement for every $a$ follows by conjugation.
\end{enumerate}

We recall two further formulas from the construction. The affine map kills $T_a^3$ for every nonseparating $a$. A separating twist around one handle has trivial linear part, and one separating two handles from two has linear part $\zeta^2 I$. For the latter type, an affine map $v\mapsto\zeta^2 v+w$ has a unique fixed point, called its centre. In the marking with four handles in a row, the twist about the first two handles has centre zero. The bridge twist $m_2$ joining the middle handles has
$$
 b(m_2)=(\zeta-1)u\otimes e_1\otimes e_0\otimes u,\qquad
 u=e_0-\zeta e_1 .
$$
It commutes with the twist enclosing these two middle handles. These formulas follow from the normalized matrices in \cite{YangFour,Yang,PaperII}. We shall only need the inequality $b(m_2)\ne0$.

\section{Finite generation of the derived subgroup of Yang's kernel}\label{sec:fgcomm}

For a finitely generated group $A$ we denote by $\Sigma^1(A)$ the set of rays of nonzero real characters for which the full subgraph on vertices of nonnegative height in a Cayley graph is connected. Here the height of a vertex is its character value. The definition is independent of the finite generating set \cite{BNS}.

\begin{theorem}\label{thm:fgcomm}
The Bieri--Neumann--Strebel invariant $\Sigma^1(N)$ is the entire character
sphere. In particular $[N,N]$ is finitely generated, and every subgroup
between $[N,N]$ and $N$ is finitely generated.
\end{theorem}

For the Johnson kernel $\mathcal K_4$, the corresponding finite generation statement follows from \cite[Theorem~B]{PaperI}. For $N$, the obstruction we must exclude is a fibration over a hyperbolic
orbicurve. We choose a lantern with two distinct affine centres and with nonzero periods on the curve stabilizers used in the proof.
The lantern relation then forces a virtually abelian image of rank
at least two inside a Fuchsian group.

\begin{proof}
\textit{From a missing ray to a functional.}
Let $Y=\mathcal T_4/N$ and let $X$ be a smooth equivariant projective
compactification as in Section~\ref{sec:level}.
Suppose the ray of a nonzero real character lies outside the Bieri--Neumann--Strebel
invariant. Since $Y$ is smooth and quasi-projective, Rogov's theorem
\cite[Theorem~A and Lemma~5.1]{Rogov} gives an algebraic fibration
$Y\to\mathcal C$ over a hyperbolic orbicurve inducing an epimorphism
$$
 \varphi:N\longrightarrow \Gamma=\pi_1^{\rm orb}(\mathcal C)
$$
through which the character factors. The coarse curve $C_0$ satisfies
$H^1(C_0;\Q)\cong H^1(\Gamma;\Q)$, since the additional orbifold
generators are torsion. Thus $H^1(C_0;\Q)$ is nonzero and injects into
$H^1(Y;\Q)$ by algebraic pullback. As $H^1(X;\Q)\to H^1(Y;\Q)$ is an
isomorphism, the latter is pure of weight one. By strictness for mixed
Hodge structures, $H^1(C_0;\Q)$ is also pure of weight one. In particular
the compactification of $C_0$ has positive genus.

Integrate a nonzero holomorphic differential on that compactification
to obtain a character $\chi:\Gamma\to\C$. The pullback class is nonzero
and belongs to $H^{1,0}(X)$. Under the period isomorphism
$H_1(N;\Q)\cong V_K$ from Section~\ref{sec:level}, the two
complex summands of $H^1(N;\C)$ are $V_Y^*$ and $\overline{V_Y}^*$.
The Hodge summands are precisely these two spaces, in some order, by
irreducibility and their distinct central characters. Replacing $\chi$
by its conjugate if necessary gives
\begin{equation}\label{eq:pencil-period}
       \chi\varphi=\ell\circ b_Y|_N,
       \qquad 0\ne \ell\in V_Y^* .
\end{equation}
In particular if the rational period span of a subgroup of $N$ is a
$K$-space on which $\ell$ is nonzero, then its image under $\chi\varphi$
has rational rank at least two. Indeed it spans both $z$ and $\zeta z$
for some $z\ne0$.

\smallskip\noindent
\textit{Which twist cubes must vanish?}
Recall $E=H/Z\cong H_1(C;\F_3)$ with its commutator pairing. For
$x\in E$ choose a lift $h_x\in H$, acting on $V_Y$, and put
$$
 A_\ell=\{x\in E:\ell h_x\in\C\ell\}.
$$
This is a subspace since lifts multiply up to scalars. It is isotropic
since any two lifts preserving the same covector line have trivial
scalar commutator.

For a nonseparating curve $a$, the rational period span of
$N\cap\Stab(a)$ is $\ker(I-R_Y(T_a))$ over $K$ by the calculation in \eqref{eq:stabinput}. Over $\C$ this is the sum of two of the three
eigenspaces of $h_{[a]}$. This follows for $d_4$ from the diagonal matrices of the fourth twist and clock and then by conjugation. If $[a]\notin A_\ell$,
$\ell$ cannot vanish on this sum, since otherwise it would be an eigenvector of the dual action of $h_{[a]}$. Thus $\varphi(N\cap\Stab(a))$
has a character of rational rank at least two. The element $T_a^3\in N$
centralizes this subgroup before applying $\varphi$. The centralizer
of any nonidentity element in a discrete subgroup of
$\mathrm{PSL}_2(\mathbb R)$ is virtually cyclic. Consequently
\begin{equation}\label{eq:killcube}
             [a]\notin A_\ell\quad\Longrightarrow\quad
             \varphi(T_a^3)=1 .
\end{equation}

\smallskip\noindent
\textit{Choosing the four handles.}
View the surface as four one-holed tori attached to a four-holed sphere.
Denote the boundary twists by $D'_i$ and the three interior twists in a
lantern relation by $J_1,J_2,J_3$, in an order with
$J_1J_2J_3=\prod_iD'_i$. Each $J_i$ separates two handles from two.
We choose a marking for which the symplectic planes $E_i$ of the four
tori satisfy
\begin{equation}\label{eq:transversal}
              A_\ell\cap(E_i\oplus E_j)=0\qquad(i\ne j).
\end{equation}
To see this, extend $A_\ell$ to a Lagrangian. In standard symplectic
coordinates $(x,y)\in\F_3^4\oplus\F_3^4$, consider
$$
 D=\{(s,t,s+t,s-t):s,t\in\F_3\}.
$$
One has $D=D^\perp$ for the ordinary dot product, and every nonzero
element has at least three nonzero entries. Hence $D\oplus D$ is a
Lagrangian meeting every sum of two coordinate planes
$\langle x_i,y_i\rangle$ trivially. Symplectic transitivity on
Lagrangians and surjectivity of the mod-three symplectic representation
give the desired marking.

We also arrange, numbering the triple cyclically if needed, that
\begin{equation}\label{eq:visible}
           \ell\bigl(b_Y(J_2J_1^{-1})\bigr)\ne0 .
\end{equation}
Start with the standard row of four handles and take as two interior
curves the cuts around the adjacent pairs $12$ and $23$. These are
the boundaries of neighbourhoods of the corresponding two tori joined
by adjacent bands in the four-holed sphere. They intersect twice and
complete to a lantern. The first has centre zero, whereas the second
commutes with $m_2$ and hence has centre fixed by $m_2$. Since
$b_Y(m_2)\ne0$, these centres differ. Both linear parts are
$\zeta^2 I$, so the period of the product of one with the inverse of
the other is nonzero. Conjugating the lantern to achieve
\eqref{eq:transversal} preserves nonvanishing. We can then conjugate
further by any lift of $H$ in $G$ without changing the planes. As $H$
acts irreducibly on $V_Y$, the translates of this period span $V_Y$ over
$\C$, which gives \eqref{eq:visible}.

\smallskip\noindent
\textit{The lantern in the Fuchsian quotient.}
Let $B$ be generated by the seven lantern twists and put $B_0=B\cap N$.
We claim that $\varphi$ kills the normal closure $L$ in $B$ of
the four $D'_i$ and the three $J_i^3$, all of which lie in $N$.
Every one- or two-handle side bounded by the indicated curves has
mod-three homology contained in one of the sums in
\eqref{eq:transversal}. Thus for each nonseparating curve in that
side, \eqref{eq:killcube} kills the cube of its twist. This includes
all conjugates of these cubes by mapping classes supported on that side.

Indeed the chain relation on a genus-$h$ side with one boundary
writes its boundary twist as the image of
$z_{2h+1}^2$, where $z_n=(\sigma_1\cdots\sigma_{n-1})^n$ is central
in the braid group on $n$ strands. By Coxeter's cubic quotient
calculation \cite[Theorem~2.1]{CabanesMarin}, the quotients obtained
by imposing $\sigma_i^3=1$ for $n=3,5$ are respectively
$Q_8\rtimes C_3$ with nontrivial action and
$C_3\times\mathrm{Sp}_4(\F_3)$. Their centres have orders two and six.
Hence $z_3^2$ and $z_5^6$ are products of conjugates of generator cubes
and their inverses. This proves the claim for the seven indicated
elements. It proves it also for their $B$-conjugates, since $B$ acts
trivially on $E$ and the same argument applies to the conjugated sides.
This use of normal closures requires $\varphi$ only on $N$.

Now $B/L$ is a quotient of the Euclidean triangle group
$\Delta(3,3,3)$ and is virtually abelian. Thus $\varphi(B_0)$ is
virtually abelian and hence virtually cyclic in the Fuchsian group
$\Gamma$. But $n=J_2J_1^{-1}$ and $J_1nJ_1^{-1}$ both belong to $B_0$.
Their images under $\chi\varphi$ are $z\ne0$ and $\zeta^2 z$ by
\eqref{eq:pencil-period}, \eqref{eq:visible} and equivariance of
periods. This contradicts virtual cyclicity.

The character sphere is therefore the full Bieri--Neumann--Strebel
invariant. By the normal subgroup criterion of Bieri, Neumann and Strebel \cite{BNS}, every subgroup containing $[N,N]$ is finitely generated. Indeed each such subgroup is normal and all characters vanishing on it have their nonzero rays in $\Sigma^1(N)$.
\end{proof}

\begin{corollary}
On all finite covers of the space $Y$ coming from abelian quotients of $N$ the first
Betti numbers are uniformly bounded, and are constant after passing
to a fixed such cover and all its further abelian refinements over $N$.
\end{corollary}
\begin{proof}
For $[N,N]\le U\le N$ of finite index, restriction to $[N,N]$
gives $b_1(U)\le162+b_1([N,N])<\infty$. Choose a cover attaining
the maximum and use injectivity of restriction by transfer.
\end{proof}

\section{Character twists and induced representations}\label{sec:ind}

Let $B$ be a group and let $\beta:B\twoheadrightarrow L$ be an epimorphism onto a free abelian group of finite rank. For a character $\eta\in T_L=\Hom(L,\C^\times)$ let $\C_\eta$ denote the one-dimensional module pulled back to $B$. A tensor product with $\C_\eta$ will also be denoted by a twist by $\eta$.

\begin{lemma}\label{finite-support}
Suppose that $J=\ker\beta$ is finitely generated. For any finite-dimensional complex $B$-module $E$ the set
$$
 \mathcal E(E)=\{\eta\in T_L:H^1(B,E\otimes\C_\eta)\ne0\}
$$
is finite.
\end{lemma}
\begin{proof}
Both $E^J$ and $H^1(J,E)$ are finite-dimensional $L$-modules. Indeed, the values of a cocycle on a finite generating set of $J$ determine it, and the action of $J$ on cohomology is trivial. The inflation--restriction sequence gives
\begin{align*}
 0&\longrightarrow H^1(L,E^J\otimes\C_\eta)
 \longrightarrow H^1(B,E\otimes\C_\eta)\\
 &\hspace{30mm}\longrightarrow (H^1(J,E)\otimes\C_\eta)^L .
\end{align*}
A finite-dimensional complex representation of $L$ admits a filtration with character quotients by simultaneous triangularization. For a nontrivial character $\nu$, the groups $H^0(L,\C_\nu)$ and $H^1(L,\C_\nu)$ vanish. In degree one, choose $s$ with $\nu(s)\ne1$ and compare a cocycle on $sx$ and $xs$ to get
$$
 (\nu(s)-1)c(x)=(\nu(x)-1)c(s).
$$
Thus $c$ is a coboundary. The long exact sequence of a filtration shows that both outer terms vanish unless $\eta^{-1}$ occurs among the finitely many character quotients of the two modules.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:bns}]
The first assertion is Theorem~\ref{thm:fgcomm}. Apply Lemma~\ref{finite-support} to $\beta=b|_N$, whose kernel contains $[N,N]$.
\end{proof}

We shall apply the following proposition both to $G$ and to $G_*$. The distinction between the dimension of a closed family and that of an ambient component is essential here.

\begin{proposition}\label{criterion}
Let $A$ be a finitely presented group with normal subgroup $B$ of finite index, and put $F=A/B$. Suppose $\beta:B\to L$ is as above with finitely generated kernel, and conjugation induces a faithful action of $F$ on $L$. Let $R$ be a finite-dimensional complex representation of $A$. Write $E=\End(R|_B)$, $m=|F|\dim R$ and
$$
 S_t=R\otimes\Ind_B^A\C_t,\qquad t\in T_L.
$$
Then
\begin{equation}\label{eq:shapiro}
 H^1(A,\End S_t)\cong
 \bigoplus_{q\in F} H^1(B,E\otimes \C_{(q t)t^{-1}}).
\end{equation}
Outside a finite union of translates of proper subtori only the identity summand can be nonzero. Suppose moreover that
\begin{enumerate}
\item $t\mapsto [S_t]$ induces a closed immersion $T_L/F\hookrightarrow X_m(A)$ and $S_t$ is generically irreducible,
\item $\dim H^1(B,E)=\operatorname{rank} L$.
\end{enumerate}
Then the image is an irreducible component. At every irreducible point outside the indicated exceptional set the ambient character variety is smooth and the differential of the family induces an isomorphism onto $H^1(A,\End S_t)$.
\end{proposition}
\begin{proof}
For a lift $a$ of $q$, put $(qt)(\beta(x))=t(\beta(a^{-1}xa))$. By the tensor identity $S_t=\Ind_B^A(R|_B\otimes\C_t)$. The dual of an induced module at finite index is the induced dual. Applying the tensor identity once more to $S_t^*\otimes S_t$ and restricting the second factor to $B$ gives
$$
 \End S_t\cong
 \Ind_B^A\bigg(\bigoplus_{q\in F}E\otimes\C_{(qt)t^{-1}}\bigg).
$$
Indeed $R$ extends to $A$, so each of its conjugate restrictions can be identified with $R|_B$ using the corresponding matrix of $R$. Shapiro's lemma proves \eqref{eq:shapiro}.

For $q\ne1$ the torus homomorphism $t\mapsto(qt)t^{-1}$ has positive-dimensional image by faithfulness on $L$. The preimage of the finite set $\mathcal E(E)$ of Lemma~\ref{finite-support} is empty or a finite union of translates of proper subtori, since a closed subgroup of a torus has only finitely many connected components. Taking the union over $q\ne1$ gives the assertion. We can include the fixed loci of these $q$ in the exceptional set.

Write $r=\operatorname{rank}L$. The image of $T_L/F$ is closed, irreducible and of dimension $r$. At an irreducible point the tangent space of the reduced character variety embeds in $H^1(A,\End S_t)$. Indeed the centralizer consists of the scalar matrices, and the tangent space of the character scheme is $H^1$ by the slice theorem, as in \cite[\S13, (16) and Theorem~53(2)]{Sikora}. Passing to the reduction gives the stated inclusion. Hence at a point as in the statement,
$$
 r\le \dim_{[S_t]}X_m(A)\le \dim T_{[S_t]}X_m(A)
 \le \dim H^1(A,\End S_t)=r .
$$
The point is smooth. An irreducible component containing the image has dimension $r$, so it equals the image. Finally $T_L\to T_L/F$ is \'etale at a point with trivial stabilizer. The differential of the closed immersion is injective and both spaces have dimension $r$, which proves the last assertion.
\end{proof}

\section{Five-sheeted covers and pairs of characters}\label{sec:covers}

Identify $\F_5^\times$ with $\Z/4$ using the generator 2. An isomorphism between two transitive covers induces a permutation of their fibres conjugating their monodromies. Since both monodromy groups are the full affine group, the permutation normalizes its characteristic subgroup of translations. This normalizer is $\Aff(5)$. The symplectic groups used below are realized by mapping classes via the integral symplectic representation and its reductions. The linear character is a primitive covector modulo four, so a symplectic change of generators puts the value 2 on $a_1$ and 1 on the other seven generators in multiplicative notation. Normalize the affine actions on the first pair to $x\mapsto2x$ and $x\mapsto x+1$. The other three pairs act by translations, hence commute. The commutator on the first pair is a nonzero translation. Translating the unique fixed point of the first generator to zero and rescaling the second translation gives the normalization. The remaining six translations are arbitrary. The centralizer of $\Aff(5)$ in the symmetric group is trivial. The normalization thus counts actual covers, with unique lifts of isomorphisms. The number for each character is $5^6$.

On the other three handles the monodromies are translations. Push the branch point along a loop in these handles. A transverse test loop acquires a peripheral loop at each crossing, with the sign of the crossing, as one sees by deleting small discs about the crossings in the swept cylinder. The change of its translation is the signed intersection number times the nonzero peripheral translation. Nondegeneracy of the handle pairing therefore gives every translation of the six coordinates. The mapping class group of those handles realizes $\Sp_6(\F_5)$ on differences. This gives transitivity on a single fibre and on ordered distinct pairs there under the character stabilizer.

\begin{lemma}\label{push}
For $\chi\ne\psi$ point pushing is transitive on the product of the two sets of covers.
\end{lemma}
\begin{proof}
Fix a peripheral loop and normalize its translation to 1. The translation part of the representation is then a crossed homomorphism for the linear character. Modulo changes of origin, its choices form a torsor under $D_\chi=H^1(C,\F_5^\chi)$, since differences vanish on the peripheral loop. Lift a push to fix the based peripheral loop by using a boundary circle. On differences the push acts through the inner automorphism of the closed group defined by the loop $\gamma$. Indeed
$$
 c(\gamma h\gamma^{-1})=\chi(\gamma)c(h)+(1-\chi(h))c(\gamma).
$$
Thus the linear action is scalar $\chi(\gamma)$, or its inverse with the opposite convention, uniformly for all characters.

The subgroup $\ker\chi\cap\ker\psi$ acts by translations on both sets. Its image surjects onto each translation space since the pushes realizing translations in the corresponding three handles can be raised to fourth powers. Its image in $D_\chi\oplus D_\psi$ is an $\F_5$-subspace stable under the two simultaneous scalars. Some push has distinct scalars, so its spectral projectors split this subspace. Both projections are full.
\end{proof}

Each cover has genus 18 by Riemann--Hurwitz. Its primitive block $H_i$ has rank 28, with Hodge numbers $(14,14)$. Lawrence--Venkatesh \cite[Theorem 8.1]{LV} give Zariski density of the subgroup of $\Pi$ fixing the covers in $\prod_i\Sp(H_i)$. Consequently any invariant subspace for this subgroup is a sum of blocks. Transitivity gives irreducibility of $R_\chi$ on $\Pi$, inequivalence for different $\chi$, and irreducibility of $\cR$ on $G_*$. The real symplectic product cannot preserve a positive definite form, so the image is unbounded. There are $4^8-2^8=65\,280$ primitive characters. This gives the dimension in Theorem~\ref{main} and
\begin{equation}\label{permutation}
                       (\End\cR)^\Pi=\C[\cS].
\end{equation}

\lead{The orbits of two characters}
Write $x,y$ for their additive classes and $\langle x,y\rangle$ for the symplectic pairing mod 4. In addition to equality the possibilities are
\begin{itemize}
\item $y=-x$,
\item $\bar y=\bar x$ modulo 2, $y\ne\pm x$, with pairing $0$ or $2$,
\item $\bar x,\bar y$ independent, with pairing $0,2,1$ or $3$.
\end{itemize}
Each case with a specified pairing is a single ordered orbit. Interchanging the characters interchanges the two odd cases. Thus six mixed representatives and their reversals suffice. In the normal form below $\bar x$ denotes reduction modulo two.

Indeed the mapping class group realizes $\Sp_8(\Z/4)$. Fix $x=e$, choose $f$ with $\langle e,f\rangle=1$, and write $y=a e+b f+w$ with $w$ in the orthogonal complement $W$. The stabilizer contains $\Sp(W)$ and the maps
$$
 f\longmapsto f+z+t e,\qquad v\longmapsto v+\langle z,v\rangle e\quad(v\in W)
$$
fixing $e$. For $b$ a unit remove $w$ and $a$. For $b$ even and $w$ primitive, choose $z$ to remove $a$ while $w+bz$ stays primitive. Then use transitivity on primitive vectors. In the remaining case $w$ is even and $a$ odd. If $b=2$ remove $w$ and use $t$ to normalize $a$. If $b=0$ and $w\ne0$, change $a$ by 2 and use transitivity on nonzero even vectors. Otherwise $y=\pm e$. Together with Lemma~\ref{push} this reduces the entire problem to pairs of individual covers.

\section{Why five directions suffice}

In this section $Y$ denotes the total space of a universal curve. Take a connected fine level $B$ of unpointed moduli with fundamental group contained in $\Gamma$. Such a level is obtained by intersecting $\Gamma$ with symplectic level three and taking the corresponding finite \'etale cover. Write $f\colon Y\to B$ for its universal curve. The dimensions of $B$ and $Y$ are $9$ and $10$. The restriction to a fibre $C$ identifies the cohomology of the fibre with that of $\Pi$. It suffices to prove the vanishing on this level, since passing to a subgroup can only enlarge the invariant subspace.

The local system $\cR$ underlies a polarized variation of Hodge structure on $Y$. Indeed, over the finite \'etale Hurwitz space labelling a cover we take the primitive summand of the cohomology of the source curves and then take finite direct image. The triviality of automorphisms over the target ensures that these identifications are canonical. Put
$$
   \End\cR=P\oplus V,\qquad
   V=\bigoplus_i\End_0 H_i\ \oplus\!
       \bigoplus_{i\ne j}\Hom(H_i,H_j),
$$
where $P$ is spanned by the individual block projectors. This decomposition is flat, respects the Hodge grading and is orthogonal for the trace pairing. The projectors commute with the Higgs field. Thus a pointwise exactness test on the entire endomorphism bundle would fail even after removing the global identity.

\begin{lemma}\label{finitevertical}
If $U$ is a complex local system of finite monodromy on $Y$, then
$$
                        H^0(B,R^1 f_*U)=0 .
$$
\end{lemma}
\begin{proof}
Choose a finite \'etale cover $r\colon X\to Y$ trivializing $U$. Write $X_b$ for the fibre of $f r$ at $b\in B$. Pullback on the fibre is injective by transfer, including when $X_b$ is disconnected. In a global parallel frame of $r^*U$, an invariant class therefore gives a tuple of invariant classes in $H^1(X_b,\C)$. By the global invariant cycle theorem for the smooth projective family $f r$, each is the restriction of a class on a smooth projective compactification of $X$. Equivalently one can split off the constant summands in perverse degree zero as in the argument below.

A class of degree one on the compactification is a sum of a holomorphic one-form and the conjugate of a holomorphic one-form. Each such form is admissible in the sense of \cite[Theorem~1.3(1)]{Fu}. It extends on a projective model, and its coefficients in cotangent frames pulled back from the pointed moduli space are regular on $X$ because the covering is \'etale over the interior. The cited theorem makes the form vanish in the direction of the moving point. Its restriction to $X_b$ is therefore zero. Conjugation and injectivity of pullback give the assertion.

Alternatively, the assertion follows directly from \cite[Corollary~17.4]{PaperII}, since a finite monodromy group preserves a positive definite Hermitian form.
\end{proof}

\lead{The harmonic criterion}
Lemma~\ref{finitevertical} applies to $P$. For $V$ we use a harmonic representative and treat pairs of blocks with equal or distinct linear characters together. Write $V^j$ for the summand changing the first Hodge index by $j$. Only $j=-1,0,1$ occur. If $\Theta$ denotes the Higgs field on $\cR$, let $\Phi$ and $\Psi$ denote exterior multiplication with the commutators by $\Theta$ and its metric adjoint, respectively. Thus $\Phi$ lowers grade by one and $\Psi$ raises it by one.

\begin{proposition}\label{pointwise}
Suppose that at some $y\in Y$, with $L=T^*_yY$ the holomorphic cotangent space, both complexes below are exact at their middle terms, with $j=1,2$.
\begin{equation}\label{test}
 V^j_y\stackrel{\Phi}{\longrightarrow}L\otimes V^{j-1}_y
       \stackrel{\Phi}{\longrightarrow}\bigwedge^2 L\otimes V^{j-2}_y.
\end{equation}
Then $H^0(B,R^1 f_*V)=0$.
\end{proposition}
\begin{proof}
We first lift the invariant classes to the total space. Product monodromy gives $H^0(C,V)=0$. Since trace identifies $V$ with its dual, the same holds in degree two. Choose smooth projective compactifications and a projective extension $\bar f\colon\bar Y\to\bar B$ unchanged over $B$. This follows by taking the closure of the graph and resolving away from $Y$, using properness of $f$. In the perverse normalization $\mathrm{IC}_{\bar Y}(V)|_Y=V[10]$ we obtain
$$
 (R\bar f_*\mathrm{IC}_{\bar Y}(V))|_B=(R^1f_*V)[9].
$$
The decomposition theorem \cite[Theorem~2.1.1]{deCataldo} applies since $V$ is semisimple. In particular $R^1f_*V$ is semisimple. The constant direct summands on $B$ extend as summands of perverse degree zero with full support, by uniqueness of intermediate extension. On the smooth compactification their extensions are shifted constant sheaves. Taking hypercohomology in degree $-9$ lifts each invariant to $IH^1(\bar Y,V)$. The lift restricts to the prescribed class on a smooth fibre by the displayed formula and proper base change.

The variation comes from smooth projective families by tensor operations, rational direct summands and finite \'etale direct image. Its local monodromies at infinity are quasi-unipotent. Its Hodge metric is therefore $0$-tame by \cite[Remark~4.22]{SZ}. The $L^2$ realization of intersection cohomology \cite[Lemma~4.13, Corollary~5.5, Theorem~7.1 and proof of Theorem~8.3]{SZ} gives a smooth harmonic representative $\alpha$ on $Y$ for a complete distinguished K\"ahler metric. For the flat differential $D=D'+D''$, put
$$
 D''=\bar\partial+\Phi,\qquad D'=\partial_h+\Psi ,
$$
where $\partial_h$ is the $(1,0)$ part of the Chern connection. The harmonic bundle identities \cite[\S\S1--2]{Simpson} give $\Delta_D=2\Delta_{D'}=2\Delta_{D''}$. To use these identities on the open manifold, apply the integrated equalities to $\eta_R\alpha$ for compactly supported cutoffs equal to one on expanding balls and with $|d\eta_R|\leq c/R$. Completeness supplies such cutoffs, with Lipschitz cutoffs allowed by approximation. Since $D\alpha=D^*\alpha=0$, the $D$-energy is bounded by a constant times $R^{-2}\|\alpha\|_2^2$. On every compact set this proves $D'\alpha=D''\alpha=0$.

Split $\alpha$ by the sum $q$ of holomorphic degree and endomorphism grade. Write $\alpha_q=a_{q-1}+b_q$ with ordinary types $(1,0)$ and $(0,1)$ and grades given by the subscripts. Both equations hold separately on each $\alpha_q$, because $D''$ preserves the sum and $D'$ raises it by one.

The locus of simultaneous exactness in \eqref{test} is open with analytic complement, by holomorphicity and the rank criterion. There $\Phi$ is injective on $V^1$, since tensoring a vector in its kernel with any covector gives a cocycle for $j=2$, where $V^2=0$. For $q=2$ the equation $\Phi a_1=0$ gives $a_1=0$. For $q=1$ the equation $\Phi a_0=0$ gives $a_0=\Phi u$ for a unique smooth $u\in V^1$ on this open set. The mixed equation reads
$$
 0=\bar\partial a_0+\Phi b_1=\Phi(b_1-\bar\partial u).
$$
Injectivity on each antiholomorphic coefficient yields $b_1=\bar\partial u$. Likewise $0=\partial_h a_0=-\Phi\partial_hu$, using the covariant closedness of the Higgs field. Exactness for $j=2$ gives $\partial_hu=0$. Since $\Psi u=0$ by grade, we have $\alpha_1=Du$.

The fibre through $y$ is a connected compact curve, so the omitted analytic subset on this fibre is finite. On a disk about each omitted point the smooth closed form $\alpha_1$ has a smooth primitive in a flat frame. Its difference from $u$ is constant on the punctured disk. Hence $u$ extends across every omitted point, and $\alpha_1$ restricts to an exact form on the whole fibre. Also $\alpha_2$ vanishes there by continuity.

For $q,q'\leq0$ the mixed terms of $\alpha_q\wedge\alpha'_{q'}$ have grade $q+q'-1<0$ and zero trace, while the pure-type terms vanish on a curve. The invariant subspace of $H^1(C,V)$ is therefore isotropic for cup product followed by trace and integration. This alternating pairing is perfect by duality. Its restriction to the invariants is perfect as well, since semisimplicity of $R^1f_*V$ makes the trivial isotypic part orthogonal to all other simple summands. The invariant subspace is zero.
\end{proof}

\lead{The linear test}
Use the Hodge decomposition in the order $(1,0),(0,1)$. On a source and a target block denote the lower-left Higgs matrices by $A_i,B_i$. Choose five tangent directions indexed by $0,\ldots,4$ and identify lower with upper spaces using invertible $A_0,B_0$, so both become $I$. For $j=1$ the degree-zero matrices $(P_i,Q_i)$ obey
$$
 B_iP_j-Q_jA_i=B_jP_i-Q_iA_j,\qquad
          (P_i,Q_i)\sim(P_i+UA_i,Q_i-B_iU).
$$
Set $P_0=0$ by the unique gauge, write $R=Q_0$ and eliminate $Q_j=P_j+RA_j$. With $L_i(X)=B_iX-XA_i$ the system becomes
\begin{equation}\label{matrix}
 L_i(P_j)-L_j(P_i)+R[A_i,A_j]=0\quad(1\le i<j\le4).
\end{equation}
It has $6\cdot14^2=1176$ rows and $5\cdot14^2=980$ columns.

\begin{lemma}\label{small}
Ranks $980$ for a distinct pair and $975$ for an equal pair imply \eqref{test} for the corresponding summand on the entire tangent space.
\end{lemma}
\begin{proof}
For an equal pair the five scalar pairs $(c_i I,c_i I)$ are independent modulo gauge by their total traces. They account for the entire residual kernel and disappear on $\End_0$. After subtracting the gauge and any scalars, a cocycle vanishes on the five directions. A further value $(P,Q)$ must satisfy $B_iP=QA_i$ there, so $P=Q$ and $L_i(P)=0$. Such a $P$ placed in slot 1 alone solves \eqref{matrix}. Hence it is zero for distinct blocks and scalar on the diagonal. Trace zero removes the scalar.

For $j=2$ the upper blocks obey $U_i=B_iU_0=U_0A_i$. The same commutant argument applies. On the diagonal a nonzero scalar $U_0$ would force all the five $A_i$ to commute, whereas the commutant is scalar and the matrices cannot all be scalar. Thus $U_0=0$ and every $U_i=0$.
\end{proof}
Five is minimal for this test on a distinct pair. With four directions only three matrix equations remain for four matrix unknowns.

\section{A degeneration of the pointed curve}\label{sec:deg}

Use four rational components $0,1,M,S$ with the mark on $M$ as in Figure~\ref{fig:dual}. The seven nodes in order are
$$
 0\to M,\quad M\to1,\quad1\to0,\quad S\to S,\quad
 0\to S,\quad1\to S,\quad S\to S.
$$
Index them from 0 to 6. The first loop on $S$ joins $0$ to $\infty$ in its coordinate $w$. The ends on $S$ of edges 4 and 5 are $1^4,2^4$, and the last loop joins $3^4$ to $4^4$. There are seven smoothing directions and three moving-point directions.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=stealth,
  component/.style={draw=blue!50!black,fill=blue!4,thick,circle,inner sep=1pt,minimum size=6mm},
  edge/.style={->,thick,draw=blue!55!black},
  num/.style={font=\footnotesize,inner sep=2.4pt}]
\node[component] (A) at (-1.7,0) {$0$};
\node[component] (B) at (1.7,0) {$1$};
\node[component] (M) at (0,1.15) {$M$};
\node[component] (S) at (0,-1.35) {$S$};
\draw[edge] (A) -- node[num,above left] {$0$} (M);
\draw[edge] (M) -- node[num,above right] {$1$} (B);
\draw[edge] (B) -- node[num,above] {$2$} (A);
\draw[edge] (A) -- node[num,below left] {$4$} (S);
\draw[edge] (B) -- node[num,below right] {$5$} (S);
\draw[edge] (S.west) .. controls +(-1.55,-.10) and +(-1,-1.2) ..
 node[num,below left,pos=.47] {$3$} (S.245);
\draw[edge] (S.295) .. controls +(1,-1.2) and +(1.55,-.10) ..
 node[num,below right,pos=.53] {$6$} (S.east);
\draw[thick] (M.north)--++(0,.32) node[above,num] {mark};
\begin{scope}[xshift=4.55cm,yshift=-.14cm]
\node[font=\small] at (0,1.2) {Branches on $S$};
\node[font=\small] at (0,-.12) {$\begin{array}{c|c}
  \text{edge}&\text{coordinate }w\\ \hline
  3&0\to\infty\\
  4&1\\
  5&16\\
  6&81\to256
 \end{array}$};
\end{scope}
\end{tikzpicture}
\caption{The dual graph of the pointed target. Each vertex has genus zero. The seven numbered edges correspond to nodes. The arrows fix the signs of the residues.}
\label{fig:dual}
\end{figure}

On the triangle the half-edge permutations are $x\mapsto-x$ except at the tail of edge 1, where the permutation is $x\mapsto 2-x$. The marked leg cancels their product by a nonzero translation. At the two ends of edge 3 use multiplication by $2^{4/m}$ and its inverse, respectively, where $m\in\{1,2,4\}$. All other half-edge permutations are trivial. In the table $ab$ denotes the transport $x\mapsto ax+b$ over $\F_5$. The transports for edges 0 and 1 are always $10,41$.

\begin{center}
\setlength{\tabcolsep}{4pt}\small
\begin{tabular}{lccccccrr}
\toprule
Cover paired with $A$&$m$&2&3&4&5&6&forward&reverse\\
\midrule
$A$ itself&1&20&20&42&42&31&975&975\\
$B$, same character&1&20&23&41&43&30&980&980\\
Inverse character&1&30&31&40&42&20&980&980\\
Same reduction, pairing 0&1&30&24&40&41&33&980&980\\
Same reduction, pairing 2&2&20&20&42&41&33&980&980\\
Independent, pairing 0&1&20&21&44&43&11&980&980\\
Independent, pairing 2&1&40&23&44&44&34&980&980\\
Independent, odd pairing&4&20&20&44&42&33&980&980\\
\bottomrule
\end{tabular}
\end{center}

The local products are identity and transport intertwines paired permutations up to inversion. On $S$ take one rational component for each orbit $O$ of the multiplier, with map $w=z^d$, $d=|O|$. Use paths along the positive ray, with small detours at the unramified points. Above $w=t^4$ label $z=t^{4/d}i^{4h/d}$ by the $h$-th sheet in cyclic orbit order, starting at the least label. At $0,1$ each component is a singleton or a double cover with two branch points. At $M$ the connected component is rational by ramification $2+2+4=8$. The marked translation and a primitive multiplier give full affine monodromy in every row. The covers $A,B$ are distinct. The two reflections force an isomorphism at $M$ to be the identity. Edges 0 and 1 then force identity at vertices 0 and 1. Edges 4 and 5 require different changes of frame at $S$.

\lead{Checking the characters}
Let $\ell_j=\log_2 a_j$ in $\Z/4$ for the multiplier of edge $j$. For each row the graph periods in compatible paths are
$$
 (\ell_0+\ell_1+\ell_2,\ \ell_3,\ \ell_6,\ \ell_0+\ell_1+\ell_5-\ell_4).
$$
Complete the necks to a homology basis using these four graph cycles. The nonzero neck data are 2 on the triangle and possibly $4/m$ on the first loop of $S$. More intrinsically, classes with zero neck data are pulled back from the graph. Their pairing with any class is evaluation on its oriented neck flow, up to an overall sign, by cutting along the necks. Thus for $m=1$ the change from $A$ pairs by twice the change of the first graph period. For $m=2,4$ the extra neck class can be represented by the dual of the path crossing the first loop once and returning inside $S$ along the chosen ray. It has zero periods on the other three paths, which can avoid this path, and on itself. Its contribution is $\pm(4/m)\ell_3(A)$, with $\ell_3(A)=1$. This also explains independence mod 2 in the odd case. These checks give all rows of the table.

\lead{Residues}
Put $o=1+4/m$. The connected lifted graph has $24+o$ edges and $7+o$ vertices. A dualizing form amounts to a residue $r_f$ for each oriented lifted edge, with opposite residue at its head and signed sum zero at every lifted vertex. All components are rational, so the dimension is 18. Trace adds residues over each base edge. Since trace after pullback is multiplication by five, the primitive kernel has dimension 14. In sheet coordinates use $r_f/d_f$ on each of the $d_f$ sheets of $f$.

\lead{The simultaneous smoothing}
Choose disjoint coordinate disks at the half-edges of the base. At a lift of local degree $d_f$ choose coordinates with $x=u^{d_f}$ and $y=v^{d_f}$. At unramified points of $S$ take $x$ or $y$ equal to $w-w_j$ and vary these disks by translation as $w_j$ varies. The monodromy condition on the transport pairs the cycles at the two ends in reverse cyclic order. For prescribed base gluing $xy=s_e^4$, each compatible pairing of the sheets of one such cycle is realized by a choice
$$
                       uv=\xi_f s_e^{4/d_f},\qquad \xi_f^{d_f}=1.
$$
Indeed the choices differ by rotating the cyclic cover of the annulus. This works simultaneously for both covers, with the same seven base parameters. Changing the root of unity only changes a local frame by a constant and leaves the calculation below unchanged. These are actual covers of the smooth pointed fibres when the $s_e$ are nonzero. The charts of the three-pointed components have no moduli. On $S$, fixing $0,1,\infty$ leaves three independent positions. Together with the seven node parameters these give local deformation coordinates for the pointed target before the fourth-power base change. Away from the node divisors the change of parameters is locally invertible.

The direct images of the relative dualizing sheaves are vector bundles by cohomology and base change, since the fibres are connected nodal curves of constant arithmetic genus. The trace and pullback of differentials extend over the central fibre. In the local model a section is $F(u,v,s)\,du/u$ with $du/u=-dv/v$ in the relative dualizing sheaf. In the coefficient of $dx/x$ its trace is the average of $F$ under $(u,v)\mapsto(\epsilon u,\epsilon^{-1}v)$ for $\epsilon^{d_f}=1$. The average is holomorphic in $x,y,s$, since the invariant monomials are generated by $u^{d_f},v^{d_f},uv$. For the marked branch point the same trace formula on regular differentials is regular downstairs. Pullback followed by trace is multiplication by five. In particular the primitive bundle is a direct summand, and we can lift a residue basis to a holomorphic frame.

\lead{The period differential}
On a smooth fibre, the pairing of the Higgs field in a tangent direction with two holomorphic forms is the Serre pairing of their product with the Kodaira--Spencer class. Indeed the connecting map for the cotangent sequence evaluated in that direction is cup product with the Kodaira--Spencer class. Restricting to the primitive summand preserves this formula by orthogonality. For a variation obtained by changing transition maps on annuli, their derivatives give the \v{C}ech vector fields for that class. The pairing is the sum of contour integrals of the contractions with the product, with each seam counted once and the common normalization $1/(2\pi i)$. One sees this directly by interpolating the vector fields with a cutoff across the annuli and applying Stokes' theorem. We may orient a whole tangent direction with either sign.

\lead{Node slots}
For $s_e\partial_{s_e}$, differentiating the transition across the annulus gives $(4/d_f)u\partial_u$. Take a fixed small circle in the $u$-chart and let all smoothing parameters tend to zero. The sections of our frame converge uniformly on this circle by holomorphicity and $v=\xi_fs_e^{4/d_f}/u$. Hence the contour integral tends to $(4/d_f)r_f r'_f$ by the residue theorem. Dividing the seven logarithmic directions by four gives
\begin{equation}\label{nodes}
                   M_e(r,r')=\sum_{f\mid e}r_f r'_f/d_f .
\end{equation}

\lead{The other three slots}
Move $w_j=j^4$ for $j=2,3,4$, keeping $0,1,\infty$ and the smoothing parameters fixed. Use fixed coordinates on the exterior of $S$ and the moving coordinates on each plumbing region. Their transition on the $S$ side at $z_l^d=w_j$ has derivative $w_j/(d z^{d-1})\,\partial_z$ for the velocity $w_j\partial_{w_j}$. The charts at the opposite end do not move. As above, take a fixed contour in the exterior coordinate and pass to the limit there. On each component $w=z^d$ write $z_k$ for its finite poles and $r_k$ for their signed residues. Since the component is rational, its differential is $\sum_k r_k\,dz/(z-z_k)$. Put $h_l(r)=\sum_{k\ne l}r_k/(z_l-z_k)$. The limiting product has double and simple pole coefficients $r_l r'_l$ and $r_l h_l(r')+r'_l h_l(r)$ at $z_l$. The value and derivative of the vector field give the contribution
\begin{equation}\label{move}
 \frac{z_l}{d}\big(r_l h_l(r')+r'_l h_l(r)\big)
                       +\frac{1-d}{d}r_l r'_l .
\end{equation}
Sum over all preimages and components. The derivative term is required even though the map is unramified at the moving point.

\lead{Exact arithmetic}
Order the slots as the seven edges followed by the three moving points. For $x=2,3,4,5,6$ use the direction $\sum_{j=0}^9x^j M_j$ in both blocks, with $x=2$ as slot zero. These five directions are independent in the tangent parameter space by Vandermonde. The table gives the ranks of \eqref{matrix} modulo 101 with $i\mapsto10$. They agree modulo 109 with $i\mapsto33$. The finite coordinates of the poles on each component are pairwise distinct after reduction at both primes, and slot zero is invertible in every row. The residue nullity is 14 both over $\Q(i)$ and after reduction. A maximal pivot minor thus gives a basis over the local ring reducing to the computed one. In each calculation all subsequent inverses have unit denominators at the chosen prime. Nonzero minors lift, and the column count or the five scalar solutions give matching upper bounds. The programs \texttt{check.py} and \texttt{edges.py} in the accompanying directory \texttt{certificate} use, respectively, full elimination in sheet coordinates and a smaller elimination in lifted-edge coordinates.

By persistence of nonzero minors these tests hold at smooth points. The log directions form a basis away from the node divisors together with the three moving-point directions. By the orbit calculation each labelled pair passes on a dense open set of connected pointed Teichm\"uller space. There are only finitely many pairs. Their open sets intersect, and Lemma~\ref{small} proves \eqref{test}. This proves \eqref{fiber}. Inflation--restriction, \eqref{permutation} and Shapiro give \eqref{level}. Finally $G$ is transitive on $\cS$, and $G_\chi$ contains the Torelli group. Putman's vanishing \cite[Corollary C]{PutmanAb} gives $H^1(G_\chi,\C)=0$, completing the proof of Theorem~\ref{main}.

\section{Finite twists of the surface representations}\label{sec:twistsurface}

\lead{The action on cohomology}
Suppose that the character of an irreducible $\rho\colon\Pi\to\mathrm{GL}(E_\rho)$ is fixed by $\Gamma\le G$. For $s\in p^{-1}\Gamma$ choose $A_s$ satisfying
$$
 A_s\rho(\gamma)A_s^{-1}=\rho(s\gamma s^{-1})\qquad(\gamma\in\Pi).
$$
Such a matrix exists by irreducibility and equality of characters. By Schur's lemma the ambiguity is scalar. Hence $s\mapsto[A_s]$ is a projective representation whose restriction to $\Pi$ is the projectivization of $\rho$. Conjugation on $\End_0 E_\rho$ gives an honest representation of $p^{-1}\Gamma$. The induced action on a cocycle $u$ is
$$
             (s u)(\gamma)=A_s u(s^{-1}\gamma s)A_s^{-1}.
$$
For $s\in\Pi$ one can take $A_s=\rho(s)$, so $s u-u$ is the coboundary of $u(s)$. This gives the action of $\Gamma$ defining $W(\rho,\Gamma)$. Passing to a smaller stabilizing subgroup can only enlarge the invariant subspace.

\lead{The Higgs edge map}
Fix a complex structure on $C$. The harmonic identification \cite[\S\S1--2]{Simpson} realizes $H^1(\Pi,\End_0\rho)$ as the first hypercohomology of the two-term complex
$$
                  \End_0 E\xrightarrow{[\theta,\,\cdot\,]}\End_0 E\otimes K_C .
$$
The edge map to sections of its first cohomology sheaf restricts to the map in the introduction. Indeed, write a Dolbeault representative as $a+b$ in types $(1,0)$ and $(0,1)$. On a disc solve $\bar\partial_E v=b$ in trace-free endomorphisms. Subtracting $(\bar\partial_E+[\theta,\,\cdot\,])v$ leaves the holomorphic form $a-[\theta,v]$. Any two local choices differ by a holomorphic endomorphism, so the classes of these forms agree in the sheaf cokernel. This construction also works where the rank of the bracket drops. Vanishing of the source therefore gives zero in every stalk.

\begin{proof}[Proof of Theorem~\ref{intro:twistsurface}]
Fix $\chi\in\cS$ and a finite-image representation $\eta$ of $\Pi$ such that $\rho=R_\chi\otimes\eta$ is irreducible. Then $\eta$ is irreducible. Since $\Pi$ is finitely generated, there are only finitely many homomorphisms from $\Pi$ to the finite matrix group $\eta(\Pi)$. Thus $[\eta]$ has finite orbit. The group $G_\chi$ fixes $[R_\chi]$ by the geometric construction, so $[\rho]$ also has finite orbit.

Let $\Gamma\le G$ be any finite-index subgroup fixing $[\rho]$. Put
$$
 \Gamma_0=\Gamma\cap G_\chi\cap\Stab_G([\eta])\cap G[3].
$$
It suffices to prove vanishing for $\Gamma_0$, since $W(\rho,\Gamma)\subseteq W(\rho,\Gamma_0)$. Let $f\colon Y\to B$ be the universal curve on the corresponding fine level. We first describe the local system $E$ on $Y$ extending $\End\eta$ on the fibre. For $s\in p^{-1}\Gamma_0$ choose $T_s$ such that
$$
 T_s\eta(\gamma)T_s^{-1}=\eta(s\gamma s^{-1})\qquad(\gamma\in\Pi).
$$
By Schur's lemma, conjugation by $T_s$ is independent of the choice and defines a representation of $p^{-1}\Gamma_0$. On $\Pi$ this is the given conjugation action. Its image is finite since it permutes $\eta(\Pi)$ and any intertwiner fixing each matrix in $\eta(\Pi)$ is scalar. Tensoring $T_s$ with the geometric action of $s$ on $R_\chi$ gives an intertwiner for $\rho$. Thus the resulting action on $\End\rho$ is the one defining $W(\rho,\Gamma_0)$.

Write $\End R_\chi=P_\chi\oplus V_\chi$ for the splitting preceding Lemma~\ref{finitevertical}, keeping just the covers with linear character $\chi$. Here $P_\chi$ is spanned by the block projectors and $V_\chi$ is its trace-orthogonal complement. On $Y$ we have
$$
 \End_0\rho=(P_\chi\otimes E)_0\oplus(V_\chi\otimes E),
$$
where the subscript on the first summand denotes the kernel of the total trace. That summand has finite monodromy, so Lemma~\ref{finitevertical} applies.

For $F=V_\chi\otimes E$ we check the hypotheses used in the proof of Proposition~\ref{pointwise}. On a fibre $H^0(C,F)=0$ by irreducibility of $\rho$, since $F\subseteq\End_0\rho$. The product of the trace pairings on $V_\chi$ and $E$ is perfect and flat, so $H^2(C,F)=0$ by duality. Equip $E$ with a parallel positive definite Hermitian metric and Hodge type $(0,0)$. Then $F$ is a polarizable complex variation with quasi-unipotent local monodromies at infinity. Its underlying local system is semisimple. Indeed, on a finite \'etale cover trivializing $E$ it is a direct sum of copies of the geometric summand $V_\chi$, and an equivariant projection onto a submodule descends by averaging over the cosets. On local sectors a parallel orthonormal frame of $E$ identifies the metric on $F$ with a direct sum of copies of the metric on $V_\chi$, so it remains $0$-tame. Its Higgs field acts on the first factor alone. Thus at a lift of the point found in Section~\ref{sec:deg}, each complex in \eqref{test} for $F$ is a direct sum of copies of the corresponding direct summand for $V_\chi$, and is exact in the middle. The product trace pairing vanishes on grades whose sum is nonzero. Hence the lifting, harmonicity and duality argument of Proposition~\ref{pointwise} gives $H^0(B,R^1 f_*F)=0$. Together the two summands give $W(\rho,\Gamma_0)=0$.

\lead{Examples in unbounded rank}
For odd $n\ge5$ define $q_n\colon\Pi\to A_n$ by sending $a_1$ to $(1\,2\,\ldots\, n)$, $a_2$ to $(1\,2\,3)$ and the other standard generators to the identity. The surface relation holds. Conjugating the three-cycle by powers of the $n$-cycle gives every consecutive three-cycle. The cycles $(1\,2\,3)$ and $(2\,3\,4)$ generate $A_4$, since the subgroup they generate is transitive on four letters and a point stabilizer has order at least three. Once $A_m$ is obtained for $m\ge4$, its double transitivity conjugates $(m{-}1, m, m{+}1)$ to every $(i,j,m{+}1)$ with $i\ne j$ in the first $m$ letters. This gives $A_{m+1}$, proving surjectivity. Let $\eta_n$ be the pullback of the representation on the sum-zero subspace of $\C^n$. This representation is irreducible by double transitivity, since the commutant on $\C^n$ has dimension two.

Let $J\triangleleft\Pi$ be the kernel of the permutation action on the covers with character $\chi$. Its image is Zariski dense in $\prod_i\Sp(H_i)$ by Section~\ref{sec:covers}, with $i$ running over these covers. For $|A_n|>[\Pi:J]$, simplicity implies $q_n(J)=A_n$. The finite-index subgroup $J\cap\ker q_n$ is still Zariski dense in the symplectic product, since the product is connected. Consequently the joint Zariski closure of $J$ is
$$
                    \Bigl(\prod_i\Sp(H_i)\Bigr)\times A_n .
$$
The tensor blocks $H_i\otimes\eta_n$ are therefore irreducible and pairwise inequivalent on $J$. Every $\Pi$-invariant subspace is a sum of such blocks, and $\Pi$ permutes them transitively. Thus $R_\chi\otimes\eta_n$ is irreducible. Its image is unbounded already on $\ker q_n$, since the unbounded image of $R_\chi$ remains unbounded on every finite-index subgroup. This gives the required nonunitary representations of rank $437\,500(n-1)$.
\end{proof}

\section{Unitary conjugates and scalar holonomy}\label{sec:scalarcurve}

\begin{proof}[Proof of Theorem~\ref{intro:scalarcurve}(1)]
Suppose first that $\rho$ preserves a positive definite Hermitian form $h$. The form $A_s^*h$ is again $\Pi$-invariant, so it is a positive multiple of $h$ by irreducibility. Consequently the action of $p^{-1}\Gamma$ on $\End_0 E_\rho$ is unitary for the Hilbert--Schmidt metric defined by $h$.

Replace $\Gamma$ by $\Gamma'=\Gamma\cap G[3]$. On the universal curve $f\colon Y\to B$ over the corresponding fine level the preceding representation gives a unitary local system $\mathcal U$. Fibre cohomology with its monodromy action identifies
$$
      W(\rho,\Gamma')=H^0(B,R^1 f_*\mathcal U)=0
$$
by \cite[Corollary~17.4]{PaperII}. This implies the assertion for $\Gamma$.

For an arbitrary field conjugate it suffices to restrict the embedding to the field generated by the entries of a finite set of generator matrices. This field is finitely generated over $\Q$, so the embedding extends to an automorphism $\sigma$ of $\C$ by extending transcendence bases and passing to algebraic closures. Applying $\sigma$ entrywise sends the intertwiners $A_s$ to intertwiners for $\rho^\sigma$. It carries cocycles to cocycles and coboundaries to coboundaries, giving a semilinear bijection
$$
                W(\rho,\Gamma)\longrightarrow W(\rho^\sigma,\Gamma).
$$
The first case applies as soon as one such conjugate is unitarizable.
\end{proof}

We prove part~(2) by adapting the separating-node argument of Fu \cite[\S5]{Fu}. The object to which we apply the change of plumbing coordinates is an endomorphism-valued Higgs field. Pairing its normal component with a parallel endomorphism on a complete test curve will give a scalar holomorphic cocycle.

\lead{The adjoint system at the separating divisor}
First, $\det\rho$ has finite image. For each standard simple generator $a$ of $\Pi$, some positive power $T_a^m$ fixes the determinant character. Applying this equality to a dual generator gives $(\det\rho(a))^m=1$. This proves the assertion in rank one, so assume $r\ge2$.

Let $c$ be as in part~(2). For the geometric argument take
$$
             \Gamma_c=\Stab_G([\rho])\cap G[3].
$$
In the splitting of $\Pi$ along $c$, the twist $T_c$ fixes one side and conjugates the other by $c$ or $c^{-1}$, with the choice of side determined by the base point. Since $\rho(c)$ is scalar, this automorphism leaves the matrices of $\rho$ unchanged. The twist is separating, so it acts trivially on homology. Hence $T_c\in\Gamma_c$. Both pointed lifts obtained by placing the mark on either side act trivially on $\End_0 E_\rho$ by Schur's lemma. The use of the full stabilizer inside $G[3]$ ensures that we have the twist itself.

Let $B$ be the smooth level corresponding to $\Gamma_c$. Over the level-three moduli space allow also curves with a single separating node of type $2+2$, and normalize this partial compactification in $B$. Keep the open boundary component selected by $c$ and omit the other boundary components. To describe the local structure, one may first order the two branches. The meridian in level three is the full twist $T_c$. Its orbit on the chosen sheet has length one, so the cover is unramified in the normal direction there. The same holds along the component by transport. The open stratum is covered \'etale locally by the product of the two moduli spaces of smooth pointed genus-two curves. An automorphism preserving the level cannot interchange the two homology summands. Its action on each integral summand has finite order and is trivial modulo three, hence is trivial by torsion-freeness of the principal congruence subgroup of level three. The action of a genus-two curve's automorphism group on homology is faithful. Indeed an automorphism acting trivially on holomorphic differentials preserves each fibre of the canonical double cover, and the hyperelliptic involution acts by $-I$ on the differentials. Thus the retained boundary is finite \'etale over the corresponding open level stratum, and a smoothing of its node has the ordinary local equation $xy=s$.

Write $Y^+$ for the total space of the stable universal curve over this partial level and $Y$ for its smooth-family locus. The space $Y^+$ is smooth and quasi-projective, including at $x=y=s=0$. The meridians around the two branches of $Y^+\setminus Y$ are the two pointed twists above, up to conjugacy. Their trivial action implies that the local system on $Y$ defined by $\End_0 E_\rho$ extends over $Y^+$. Indeed the kernel on fundamental groups is normally generated by these meridians.

The extended system $\mathcal U$ is semisimple. The inverse image in $\mathrm{GL}(E_\rho)$ of the projective intertwiner group contains $\rho(\Pi)$, so its Zariski closure acts irreducibly. The fixed space of the unipotent radical is nonzero and invariant under the closure. The radical therefore acts trivially, and the closure is reductive. Its conjugation representation on $\End_0 E_\rho$ is completely reducible, and extension over the boundary does not change the monodromy image.

Choose a smooth projective compactification of $Y^+$ with simple normal crossings boundary. By Mochizuki \cite[Theorem~1.1]{Mochizuki}, see also \cite[Remark~4.22(2)]{SZ}, the system $\mathcal U$ admits a pluriharmonic metric $h$ on $Y^+$. Write $\Xi$ for the Higgs field and $\nabla_h=\partial_h+\bar\partial_h$ for the Chern connection of the associated Higgs bundle. Thus the flat connection is $\nabla_h+\Xi+\Xi^{*h}$ and
$$
        \bar\partial_h\Xi=0,\qquad
        \Xi\wedge\Xi=0,\qquad \partial_h\Xi=0 .
$$
In the last equation $\partial_h$ is the covariant exterior derivative of type $(1,0)$ on endomorphism-valued forms.

\lead{Moving an attaching point}
Fix smooth genus-two curves $L,R$, each with a finite map to an elliptic curve, and attach $a\in L$ to $b\in R$. For example one can take double covers branched at two points. We shall vary $a,b$ and the point $z$ of the universal curve on this one pair of components. This suffices since the monodromy on a single nearby smooth fibre determines the conjugacy class of the adjoint representation.

Hold $b$ fixed. We use complete smooth test curves $T$ in the sense of maps to the boundary of $Y^+$, with $a\colon T\to L$ finite and nonconstant. If $z$ lies on $R$, hold it fixed away from $b$ and vary $a$ freely. If $z$ lies on $L$, choose a finite map $u\colon L\to E$ to an elliptic curve. For a general $d\in E$ use a component of the curve
$$
                        u(z)=u(a)+d .
$$
Taking $d\ne0$ outside the differences of branch values makes this curve smooth and disjoint from the diagonal. Each component maps finitely onto $L$. These choices cover a dense open set of pairs $(a,z)$. In both constructions lift to the chosen level by a finite base change and take a smooth connected component. One can pass through any prescribed point above the test by choosing the component containing it.

Choose a coordinate on $R$ at $b$ and let $v_b$ move $b$ with unit speed, keeping the components, $a$ and the spatial point $z$ fixed. This gives a holomorphic tangent field along $T$. The endomorphism $X=\Xi(v_b)$ is holomorphic and commutes with the Higgs field restricted to $T$ by integrability. For the induced harmonic bundle on endomorphisms it follows that $D''X=0$, where $D''=\bar\partial_h+[\Xi|_T,\,\cdot\,]$. On the compact curve $T$ the harmonic bundle identities \cite[\S2]{Simpson} give $\Delta_{D'}=\Delta_{D''}$. On sections the adjoints vanish for degree reasons. Hence $D'X=0$ as well. Its component of type $(1,0)$ is $\partial_h X$, so $X$ is Chern-parallel and has constant norm on $T$.

Use coordinates $u_i,u_j$ at $a$ on $L$ with $u_j=\varphi(u_i)$. Let $x_i=u_i-u_i(a)$ and fix a centered coordinate $y$ at $b$ on $R$. Put $A=\varphi'(u_i(a))$ and $B_2=\varphi''(u_i(a))/2$. For the smoothing velocities $n_i,n_j$ of $x_i y=s_i$ and $x_j y=s_j$ with the exteriors and the mark fixed, the transformation law is
\begin{equation}\label{eq:smoothingvelocity}
                 n_i=A n_j+(B_2/A)v_b .
\end{equation}
Indeed $x_j=A x_i+B_2 x_i^2+O(x_i^3)$. Over $s_i=\epsilon$ with $\epsilon^2=0$, the substitution $y_j=y A x_i/x_j$ gives $x_jy_j=A\epsilon$ and, on the right overlap, $y_j=y-(B_2/A)\epsilon$. This is precisely the indicated displacement of the center with the exterior point fixed, as in \cite[(5.1)]{Fu}.

With the Hermitian pairing linear in the first variable, put $h_i=\langle\Xi(n_i),X\rangle_h$. These functions are holomorphic along the test, since the smoothing velocities are local holomorphic sections of the restricted tangent bundle and $X$ is parallel. Pairing \eqref{eq:smoothingvelocity} with $X$ and applying $da\colon a^*K_L\to K_T$ gives
$$
 h_i\,d(u_i\circ a)-h_j\,d(u_j\circ a)
              =\tfrac12\|X\|_h^2\,d\log(\varphi'\circ u_i\circ a).
$$
The left side is a \v{C}ech coboundary. Up to a nonzero normalization the logarithmic differentials on the right represent $c_1(a^*K_L)$ in $H^1(T,K_T)$. This class is nonzero since $\deg(a^*K_L)=2\deg(a)>0$, also when $a$ ramifies. It follows that $X=0$. Varying the tests and using continuity gives $\Xi(v_b)=0$ on both components away from collisions. Interchanging $L$ and $R$ gives $\Xi(v_a)=0$ there as well.

\lead{From the node to the fibre}
We explain why the preceding vanishing for attaching velocities forces vanishing in the direction of the spatial point. Let $\eta$ be the coordinate of $b$ in a fixed chart on $R$ and write $y=z_R-\eta$ on the right component. In the total space with equation $xy=s$, the attaching velocity on the left branch $y=0$ is $\partial_\eta$ with $x$ fixed. On the right branch $x=0$ it is $\partial_\eta-\partial_y$ with $z_R$ fixed. By continuity $\Xi$ kills both vectors at the node, so it kills $\partial_y$ there.

In the coordinates $(\eta,z_R)$ on the right branch put $V=\partial_\eta|_{z_R}$ and $Z=\partial_{z_R}|_\eta$. They commute and $\Xi(V)=0$. The equation $\partial_h\Xi=0$ gives
$$
                 \nabla_{h,V}\Xi(Z)=\nabla_{h,Z}\Xi(V)=0 .
$$
Holomorphicity gives $\nabla_{h,\bar V}\Xi(Z)=0$ too. At fixed $z_R$ parallel transport in $\eta$ from the diagonal $\eta=z_R$ therefore gives $\Xi(Z)=0$ nearby. Holomorphic continuation in $z_R$ gives vanishing on the entire component. The same argument applies on the left.

\begin{proof}[Conclusion of the proof of Theorem~\ref{intro:scalarcurve}(2)]
On each component of the nodal fibre the flat connection of $\mathcal U$ now equals its metric connection. Both monodromy groups preserve the same Hermitian form at the node. The fundamental group of the nodal fibre is the free product of the two component groups. Over a small transverse smoothing disc the total family retracts onto the nodal fibre, with specialization collapsing the separating circle. This follows by collapsing the plumbing annulus to the two discs meeting at the node and using the product trivialization on the exteriors. Since $\mathcal U$ extends across the node, the adjoint monodromy on a nearby smooth fibre is consequently unitarizable.

The adjoint embedding of $\mathrm{PGL}_r(\C)$ into $\mathrm{GL}(\End_0\C^r)$ has closed image. Thus the projective image of $\rho$ is relatively compact. Its determinant has finite image as shown above, and the map
$$
 \mathrm{GL}_r(\C)\longrightarrow\mathrm{PGL}_r(\C)\times\C^\times,
       \qquad A\longmapsto([A],\det A)
$$
is a finite covering. It follows that $\rho(\Pi)$ has compact closure. Averaging a positive definite Hermitian form proves unitarizability. Part~(1) now gives the vanishing for every finite-index stabilizing subgroup.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{intro:integralscalar}]
Let $K$ be a number field over which the given integral model is defined. Every embedding of $K$ into $\C$ preserves irreducibility, the finite-orbit condition and scalar holonomy along $c$, by extension to an automorphism of $\C$. Thus every conjugate is unitarizable by Theorem~\ref{intro:scalarcurve}(2). The traces of image matrices lie in $\mathcal O_K$ and are bounded by $r$ under every archimedean embedding. The lattice embedding of $\mathcal O_K$ shows that only finitely many traces occur. By Burnside's theorem one can choose image matrices $B_1,\ldots,B_{r^2}$ forming a basis of the matrix algebra over $\C$. The numbers $\tr(AB_i)$ determine $A$ by the perfect trace pairing and, for $A\in\rho(\Pi)$, are themselves traces of image matrices. Hence there are only finitely many possible $A$.
\end{proof}

\section{Where deformations live}

Fix $\chi$ and put $H=G_\chi$ and $H_*=p^{-1}H$. Write $\widehat R_\chi$ for the geometric extension of $R_\chi$ to $H_*$. The following also describes the deformation problem over rings with nilpotents.

\begin{proposition}\label{formal}
For a finite-dimensional complex representation $U$ of $H$ put
$$
       D(U)=\Ind_{H_*}^{G_*}(\widehat R_\chi\otimes p^*U).
$$
If $U$ is irreducible, so is $D(U)$. If $U$ has finite image, the construction induces an equivalence of the formal deformation groupoids of $U$ and $D(U)$ over local Artin $\C$-algebras, with identifications on the special fibre. In particular, for $U$ of finite image,
$$
 H^1(G_*,\End D(U))\cong H^1(H,\End U).
$$
\end{proposition}
\begin{proof}
On $\Pi$ the representation is the sum of the inequivalent $R_\psi$, each with multiplicity $\dim U$. A submodule is determined by a subspace of the $\chi$-multiplicity space preserved by $H$. This proves the first assertion.

On a finite-index normal subgroup of $G$ contained in the kernel of $U$ and all its conjugates, the action on the multiplicity coordinates is trivial, using coset representatives for induction. Equation \eqref{fiber} therefore gives
$$
                   H^1(\Pi,\End D(U))^G=0.
$$
The commutant of $\Pi$ is $\Ind_H^G \End U$ as a $G$-module. Inflation and Shapiro give the displayed isomorphism.

For the formal assertion pass across a small extension with kernel $J$ annihilated by the maximal ideal. Having made the action on $\Pi$ constant modulo $J$, lift this change of basis. The discrepancy on $\Pi$ is a cocycle with values in $\End D(U)\otimes J$. Its class is $G$-invariant. Indeed comparison with conjugation by any lift in $G_*$ changes the discrepancy only by the coboundary of the error of that lift. More explicitly, for the lifted representation $\rho_A$ and the original $\rho_0$, the matrix $\rho_A(g)\rho_0(g)^{-1}$ modulo $J$ centralizes the constant $\Pi$-action. Lift this centralizing matrix in the commutant, which is a product of matrix algebras. The remaining factor is identity modulo $J$ and contributes the stated coboundary. The class vanishes, so conjugation by a matrix equal to identity modulo $J$ makes the action on $\Pi$ constant. Induct on length.

With the action of $\Pi$ fixed, each lift of a mapping class permutes the isotypic factors as before. On the $\chi$-factor divide the $H_*$-action by $\widehat R_\chi$. By Schur's lemma its remaining matrices act on the multiplicity space, factor through $H$, and form a deformation of $U$. Induction recovers every other factor. Intertwiners preserving the special-fibre identifications are likewise determined by their maps on this multiplicity space.
\end{proof}

\begin{corollary}\label{unbounded}
There are irreducible, nonunitary, cohomologically rigid representations of $G_*$ in unbounded rank whose point-pushing image is infinite.
\end{corollary}
\begin{proof}
Take an irreducible $U$ of $H$ factoring through a finite symplectic quotient. Its kernel contains the Torelli group, so $H^1(\ker U,\C)=0$ by \cite{PutmanAb}. Inflation--restriction and averaging give $H^1(H,\End U)=0$. Apply Proposition~\ref{formal}. The point-pushing action contains $R_\chi$.

For every odd prime $\ell$ the map $H\to\Sp_8(\F_\ell)$ is onto, since $H$ contains fourth powers of all nonseparating twists. Consider the permutation representation on lines of $\F_\ell^8$. There are three ordered pair orbits by Witt extension, given by equality, distinct orthogonal lines, and nonorthogonal lines. Its commutant has dimension three. Thus apart from the constants it is the sum of two inequivalent irreducibles. The larger has dimension at least $\big((\ell^8-1)/(\ell-1)-1\big)/2$.
\end{proof}

\section{The two components of dimension 162}\label{sec:fam}

Recall the notation of Section~\ref{sec:level}. Let $N_*=p^{-1}N$ and fix $\chi\in\cS$. Although $\cR$ is rigid on $G_*$, its restriction to $N_*$ has nonzero cohomology. We determine exactly which infinitesimal deformations occur.

\begin{corollary}\label{scalar}
The restriction $\cR|_{N_*}$ is irreducible. Scalar endomorphisms induce an isomorphism
$$
 H^1(N_*,\C)\longrightarrow H^1(N_*,\End\cR),
$$
and both sides have dimension $162$. In particular $H^1(N_*,\End_0\cR)=0$.
\end{corollary}
\begin{proof}
Let $G[4]$ denote the kernel of the action on homology modulo four. The subgroup generated by the cubes of all nonseparating twists has the full mod-four symplectic image, since transvections have order four and generate that image. This gives the two identities
\begin{equation}\label{cube}
       NG_\chi=G,\qquad b(N\cap G[4])=\Lambda .
\end{equation}
Indeed any $n\in N$ can be corrected modulo four by a product of cubes without changing its translation. In particular $\cR|_{p^{-1}N}$ is irreducible by transitivity and product monodromy. Its first cohomology with endomorphism coefficients has dimension $b_1(N\cap G_\chi)\ge162$ by \eqref{level} and transfer. In fact $\Gamma=G_\chi$ contains the Torelli group, so \eqref{eq:level-rank} gives equality. Inflation of $H^1(N,\C)$ to $H^1(N_*,\C)$ is injective. The inclusion of scalar matrices is split by normalized trace, hence the $162$ independent inflated characters already account for all classes. Splitting off the trace proves the assertion.
\end{proof}

For $t\in T$ recall the two representations
$$
          U_t=\Ind_N^G(t\circ b|_N),\qquad
          W_t=\cR\otimes p^*U_t .
$$
\begin{proposition}\label{families}
These families induce closed embeddings
$$
             T/Q\ \lhook\joinrel\longrightarrow X_d(G),\qquad
             T/Q\ \lhook\joinrel\longrightarrow X_{D_0d}(G_*).
$$
Over the free locus of $T$ both representations are irreducible and have at least 162 independent first-order deformations. In the second family the restriction to $\Pi$ is always $\cR|_\Pi^{\oplus d}$, with infinite image. The first family contains a Zariski-dense set of finite-image irreducibles. The second has a Zariski-dense set of irreducibles to which Proposition~\ref{formal} applies.
\end{proposition}
\begin{proof}
The free locus is nonempty and open by faithfulness. The restriction of $U_t$ to $N$ is the sum of its $Q$-translates as characters. For $t$ free these weights are distinct and permuted transitively. By \eqref{cube} they remain distinct on $N\cap G_\chi$ and $G_\chi$ still permutes them transitively. This proves irreducibility of $U_t$ and of $U_t|_{G_\chi}$. The projection formula gives $W_t=D(U_t|_{G_\chi})$ in the notation of Proposition~\ref{formal}, whose irreducibility argument requires no finiteness.

The matrices in coset bases are Laurent polynomial in $t$, and conjugating the inducing character does not change the isomorphism class. For $n\in N$ the traces are
$$
                       \tr U_t(n)=\sum_{q\in Q}t(q\,b(n)).
$$
These sums span $\C[\Lambda]^Q$, since every lattice element occurs. Thus pullback on coordinate rings is onto. This proves the first closed embedding.

To see that the invariant morphisms are defined at all parameters, choose fixed coset representatives and take the matrices of the induced representations in the corresponding bases. The GIT quotient assigns to each representation the character of its semisimplification. Invariance follows from the intertwiner given by a change of the inducing coset. The categorical property of a finite group quotient gives the maps on $T/Q$.

For the second family choose $n\in N\cap G[4]$ with any prescribed $b(n)$. There exists a lift $\widehat n\in G_*$ with $\tr\cR(\widehat n)\ne0$. Indeed $n$ fixes every linear character. By multiplying a lift by a point push we can fix at least one individual cover. Vary the lift further by the subgroup of $\Pi$ fixing all covers. The trace is a sum of matrix coefficients on the fixed blocks. On the full product of symplectic groups this function is nonzero, since on one fixed block it has the form $\tr(MX)$ for invertible $M$ and variable $X$ in the symplectic group. That function is nonconstant by the linear span of the standard representation and $-I$ in the group. Product density supplies the desired lift. Now
$$
      \tr W_t(\widehat n)=\tr\cR(\widehat n)\sum_{q\in Q}t(q\,b(n)).
$$
Again every orbit sum occurs up to a nonzero constant.

Over free points the quotient map from $T$ is \'etale. Differentiating the families gives 162 independent cohomology classes, since a coboundary differentiates every trace to zero and these traces generate the quotient ring. Torsion points are dense in $T$ and give finite-image $U_t$. The restriction assertion follows from the definition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:components}]
For the first family apply Proposition~\ref{criterion} with $(A,B,R)=(G,N,\mathbf 1)$ and $\beta=b|_N$. Its kernel is finitely generated by Theorem~\ref{thm:fgcomm}. The identity summand in \eqref{eq:shapiro} has dimension $b_1(N)=162$.

For the second family take $(A,B,R)=(G_*,N_*,\cR)$ and $\beta=b|_N\circ p|_{N_*}$. There is an exact sequence
$$
 1\longrightarrow\Pi\longrightarrow\ker\beta
 \stackrel{p}{\longrightarrow}\ker(b|_N)\longrightarrow1 .
$$
The outer groups are finitely generated, hence so is the middle group. Induction from $N_*$ of the character $t\circ\beta$ gives $p^*U_t$ by identifying the coset spaces. The dimension hypothesis is Corollary~\ref{scalar}. In both cases $Q$ acts faithfully on $\Lambda$ since the periods span $V_K$ and $Q$ is the linear image. Proposition~\ref{families} supplies the remaining hypotheses of Proposition~\ref{criterion}.
\end{proof}

\begin{remark}
There is a second way to obtain generic vanishing for the off-diagonal summands. It uses the injectivity of cup product on $\bigwedge^2 H^1(N,\C)$ established in \cite[Theorem~9.2]{PaperII} instead of finite generation of the period kernel. Indeed, the traceless summand on $N_*=p^{-1}N$ has vanishing first cohomology at the trivial character. The same holds in a Zariski neighbourhood of that character by upper semicontinuity, using a finite presentation. For scalar coefficients, inflation identifies $H^1(N,\C_\nu)$ with $H^1(N_*,p^*\C_\nu)$ except possibly for finitely many characters $\nu$, since $H^1(\Pi,\C)$ is finite dimensional.

For any nontrivial subtorus of $T$ choose a nonzero tangent character $\lambda\colon N\to\C$. We claim that $H^1(N,\C_{\exp(s\lambda)})$ vanishes for some arbitrarily small nonzero $s$. Otherwise solve the cocycle equations over the field of meromorphic germs at zero, imposing $z_s(g_0)=0$ for one fixed $g_0$ with $\lambda(g_0)\ne0$. This condition removes the one-dimensional space of coboundaries when $s\ne0$ is small. A nonzero solution exists because the rank minors for the finite linear system vanish identically whenever they vanish for all small nonzero $s$. Multiplication by a power of $s$ gives a holomorphic solution on the generators with $z_0\ne0$. Its constant term is an additive character, and its first-order equation gives $\lambda\smile z_0=0$ in cohomology. Injectivity of cup product implies $z_0\in\C\lambda$, contradicting $z_0(g_0)=0$. This proves the claim. Applying it to the positive-dimensional images of $t\mapsto (q t)/t$ and using semicontinuity gives generic vanishing. Finite generation gives more. Only finitely many ratio characters $\nu=(qt)t^{-1}$ can contribute. Their inverse images in the parameter $t$ can still have positive dimension.
\end{remark}

\lead{The geometric part of Litt's question}
Choose a basis of $\Lambda$ and send its $162$ elements to distinct rational primes, including $2$. This character is injective, hence has trivial stabilizer. Some $n\in N$ has 2 as an eigenvalue of $U_t(n)$. Monodromy of integral cohomology acts by integral automorphisms on its free part, so its eigenvalues and those of any complex subquotient are algebraic units. This excludes the proposed Kodaira--Parshin origin, even after finite base change. The same argument works for $W_t$ because $\cR$ preserves the lattice given by the kernels of the integral trace maps. Thus an eigenvalue of $W_t$ at a lift of $n$ is $2$ times an algebraic unit. On a finite-index subgroup a positive power of this lift remains, with the same obstruction. One can even obtain unitary $U_t$ by using ratios $\pi_j/\overline{\pi_j}$ of Gaussian primes over distinct split rational primes. Valuations show that these numbers are multiplicatively independent and are not algebraic integers.

\section{An obstruction in degree nine}\label{sec:perverse}

We return to the notation $X,Y$ of Section~\ref{sec:level}. Write $A=\operatorname{Alb}(X)$, let
$a:Y\to A$ be the restricted Albanese map and put
$Z_a=\overline{a(Y)}$. By the Albanese calculation in \cite[Theorem~9.1]{PaperII},
$a$ is quasi-finite, $\dim Z_a=9$, and the affine $Q$-action on $A$
preserves $Z_a$ and acts irreducibly on $T_0A$ of dimension $81$.
Let $d_a$ be the generic degree onto $Z_a$ and let $\delta$ be the
number of zeros of a general invariant one-form of $A$ restricted to
the smooth locus of $Z_a$.

\begin{theorem}\label{thm:middle}
For every finite-dimensional complex $N$-module $M$,
$$
          \dim H^9(N;M)\ \ge\ d_a\delta\dim M\ \ge\ 3\dim M .
$$
For a general rank-one character $\rho$ in the identity component,
$H^i(N;M\otimes\C_\rho)=0$ for $i<9$.
\end{theorem}
\begin{proof}
First, $\delta>0$. Consider the conormal bundle over the smooth locus
of $Z_a$, projected to $T_0^*A$. If this projection were not dominant,
its general fibre over its image would have positive dimension, since
the bundle has dimension $81$. A general covector in the image would
therefore vanish along a positive-dimensional subvariety. It then
annihilates the tangent space of a positive-dimensional abelian
subvariety of $A$. Take the closure of an irreducible fibre component
of positive dimension and differentiate a sufficiently long sum of
differences of its points, dominant onto the abelian subvariety they
generate. There are only countably many such abelian subvarieties,
by their rational homology. Irreducibility over $\C$ forces the whole
image to lie in one of these annihilators. Its linear span would be a
nonzero proper $Q$-invariant subspace of $T_0^*A$, a contradiction.
Thus the projection is generically finite and dominant. The conormal over the smooth locus is dense in its closure. The complement has dimension less than $81$, so its projection misses a general covector. The degree of the conormal projection is therefore
$\delta$. The central element acting by a primitive cube root on $T_0A$
preserves each zero set and has only finitely many fixed points on $A$.
A general form avoids zeros at all those smooth points. Thus $3\mid_a\delta$.

Let $\mathcal M$ be the local system on $Y$ defined by $M$ and put
$F=Ra_*\mathcal M[9]$. Its perverse cohomology sheaves
$P_j={}^p\!\mathcal H^j(F)$ vanish for $j<0$.
Indeed the Verdier dual $Ra_!\mathcal M^\vee[9]$ satisfies the
perverse support condition, since its stalks are concentrated in degree
$-9$ by quasi-finiteness and its support has dimension at most nine.
For a general rank-one local system $L$ on $A$, generic vanishing
\cite[Theorem~1.1]{BSS} gives $H^k(A,P_j\otimes L)=0$ for all
$k\ne0$ and all $j$ simultaneously. The perverse spectral sequence
and projection formula give
$$
 H^{9+j}(Y,\mathcal M\otimes a^*L)\cong H^0(A,P_j\otimes L).
$$
These twists range over the identity component since $a_*$ on
rational first homology is an isomorphism. The induced map of character tori is an isogeny. A proper closed exceptional set has proper closed image, proving the asserted generic vanishing.

Over a dense smooth open in $Z_a$, the map is finite \'etale
of degree $d_a$, so $P_0$ there is a local system of rank $d_a\dim M$
shifted by nine. Thus its characteristic cycle contains the conormal
closure of $Z_a$ with precisely that multiplicity. By the index formula
of Franecki--Kapranov \cite[Theorem~1.3 and Corollary~1.4]{FK},
the Euler characteristic is the sum of the Gaussian degrees of
the conormal components with their nonnegative multiplicities. Hence
$$
 \dim H^0(A,P_0\otimes L)=\chi(A,P_0)\ge d_a\delta\dim M .
$$
The lower bound persists at the trivial twist by upper semicontinuity,
as $Y$ is a $K(N,1)$ of finite CW type.
\end{proof}

\begin{corollary}\label{cor:middle}
Every finite-index $U\le N$ satisfies $b_9(U)\ge3[N:U]$.
Every normal subgroup $U$ with infinite abelian quotient $N/U$ is
finitely generated but has infinite ninth rational Betti number.
In particular it is not of type $\mathrm{FP}_9(\Q)$.
\end{corollary}
\begin{proof}
For finite index use Shapiro's lemma with $\C[N/U]$. In the second
case finite generation follows from Theorem~\ref{thm:fgcomm}. First
suppose $N/U=\Z^r$, $r>0$. Over the Laurent ring $\C[\Z^r]$ the
finite free cellular chain complex of the cover has ninth homology of
positive rank since over the fraction field the Betti number equals its
generic specialization, positive by Theorem~\ref{thm:middle} and
duality of finite-dimensional cellular chain and cochain complexes with inverse characters. Thus $b_9(U)=\infty$. For a
general infinite abelian quotient, remove its finite torsion subgroup
and apply transfer from the resulting kernel to $U$.
\end{proof}

In fact the homological Bieri--Neumann--Strebel--Renz invariant
$\Sigma^9(N;\Z)$ is empty. The degree-nine rank-one homology jump
locus is the entire character variety by Theorem~\ref{thm:middle},
so its exponential tangent cone is the entire character space.
Apply \cite[Theorem~1.1(1)]{PapadimaSuciuJump}.

\appendix

\section{From affine periods to fixed character varieties}\label{isofixed}

We consider the surface group used in the construction of \cite{YangFour}. Write $G_3=\Mod(S_3)$ for the closed mapping class group and use $X_{\mathrm{GL}_n}$ and $X_{\mathrm{SL}_n}$ for the reduced character varieties with the indicated targets.
Fu induces a one-parameter family of rank-$81$ representations from
an integral period on a cover \cite[Sections~4--6]{FuSurface}.
Keeping the entire translation lattice gives a single quotient of the
surface group on which one can count parameters in every rank.

\subsection*{The affine quotient}
Put $\pi_3=\pi_1(S_3)$, $\OO=\Z[\zeta]$, $K=\Q(\zeta)$ and
$V_3=(K^3)^{\otimes3}$. In the basis indexed by $\F_3^3$, let
$A_i$ shift the $i$th index by one and let $C_i$ multiply by
$\zeta^{-x_i}$. The homomorphism $\rho:\pi_3\to H_3=\langle A_i,C_i\rangle$
sends $a_i,b_i$ to $A_i,C_i$. Each $[A_i,C_i]=\zeta I$, so the
surface relation holds. The centre $Z_3=\langle\zeta I\rangle$ has
order three and $H_3/Z_3\cong\F_3^6$ has the nondegenerate alternating
commutator pairing. In particular $|H_3|=3^7$.

Let $v=(e_0-\zeta e_1)^{\otimes3}$. On each handle define
$$
 z(s)=(\rho(s)-I)\lambda_i v\qquad
 (s\in\langle a_i,b_i\rangle),\qquad
 (\lambda_1,\lambda_2,\lambda_3)=(1,-\zeta^2,0).
$$
The cocycle extends across the relator since
$\lambda_1+\zeta\lambda_2+\zeta^2\lambda_3=0$. Write
$$
 \Gamma_3=(\rho,z)(\pi_3),\qquad P=z(\ker\rho),\qquad
 1\longrightarrow P\longrightarrow\Gamma_3\longrightarrow H_3
 \longrightarrow1 .
$$
The two commuting linear shifts on the first two handles give
$$
 z([a_1,a_2])=(\lambda_2-\lambda_1)(A_1-I)(A_2-I)v,\qquad
 e_{000}^*z([a_1,a_2])=\zeta .
$$
Thus $P\subset\OO^{27}$ is nonzero and stable under $H_3$.
Its rational span is a $K$-space by the central action. The clocks
separate the coordinate lines and the shifts permute them transitively,
so $P\otimes\Q=V_3$ and $P$ has rank $54$.
Here $z$ is an affine cocycle for the surface group, distinct from
the genus-four cocycle $b$. We use the affine intertwining theorem of Fu and Yang
\cite{FuSurface}, \cite[Proposition~3.2 and Theorem~3.3]{YangFour}.
Every pointed mapping class acts on $(\rho,z)$ by conjugation by an
affine transformation of $V_3$, and the linear parts of these
intertwiners form a finite group.

\begin{theorem}\label{charactergrowth}
There is a single finite-index subgroup $\Delta\le G_3$ fixing every
complex character factoring through $\Gamma_3$, simultaneously in
all ranks. For the varieties of semisimple characters one has
$$
 \dim X_{\mathrm{GL}_n}(\Gamma_3)
 =\dim X_{\mathrm{SL}_n}(\Gamma_3)
 =2\left\lfloor n/81\right\rfloor .
$$
Every irreducible representation of $\Gamma_3$ with infinite image has
dimension divisible by $81$. In rank $81$ the special linear character
variety of this quotient has at least $1120$ irreducible components of
dimension two.
\end{theorem}

\begin{proof}
\emph{One subgroup for all ranks.}
The intertwiners preserve $\Gamma_3$. Point pushes act by inner
automorphisms, so we have a map $G_3\to\operatorname{Out}(\Gamma_3)$.
After passing to finite index in the pointed group, the intertwiners
are translations. They fix $P$ pointwise and induce the identity on
$H_3$. For such an automorphism $\alpha$, the difference
$\alpha(x)x^{-1}\in P$ depends only on the image of $x$ in $H_3$
and defines a cocycle. A coboundary gives conjugation by an element
of $P$. The group $H^1(H_3,P)$ is finite since it is finitely
generated and killed by $|H_3|$. The outer image is therefore finite.
Take $\Delta$ to be its kernel.

\emph{Counting weights.}
In an irreducible representation the $P$-weight spaces form a single
$H_3$-orbit of equal multiplicities. Indeed the sum of the simultaneous
eigenspaces is nonzero and invariant, as is the sum over any one
orbit. Let $B\le H_3$ stabilize a weight. The possible weights lie in
$\Hom(P,\C^\times)^B$, of dimension $\dim_\Q(V_3^B)$ by taking
coinvariants. If $B$ meets $Z_3$ nontrivially this dimension is zero,
and all such weights have finite order. Otherwise $B$ injects into
an isotropic subspace of $H_3/Z_3$, so $|B|\le 27$. Each noncentral
element has trace zero on $V_3$, by the shift and clock formulas. Thus
$$
 \dim_\Q(V_3^B)=\frac{54}{|B|},\qquad
 [H_3:B]=\frac{2187}{|B|}=81\cdot\frac{27}{|B|}.
$$
An infinite image requires an infinite-order weight since $P$ has
finite index. This proves the divisibility assertion.

Restriction of semisimple characters to $P$ has finite fibres.
Indeed for an irreducible summand choose a weight and lifts of $B$
to $\Gamma_3$. On its weight space the lifts multiply up to prescribed
scalars obtained by evaluating the weight on the products of lifts
times the inverse lift of the product. This gives a module for a twisted
group algebra of the finite group $B$. The module is simple, since
the translates of a proper nonzero submodule would form a proper
subrepresentation. Its translates recover the summand by induction,
and a finite-dimensional algebra has only finitely many simple modules.
The assertion follows by direct sums.

There are finitely many choices of stabilizers and multiplicities in
rank $n$. Each orbit contributing parameters uses at least $81k$
dimensions for at most $2k$ parameters, with $k=27/|B|$ integral.
Taking the union over these choices and using finite fibres gives
the upper bound.

\emph{The fixed surfaces.}
Put $B_0=\langle C_1,C_2,C_3\rangle$, let $L$ be its preimage in
$\Gamma_3$, and let $\ell=e_{000}^*$. Since $B_0$ fixes $\ell$,
$\beta(h,t)=\ell(t)$ is an additive homomorphism $L\to\OO$.
Already $\ell(P)=\OO$, by the value $\zeta$ above and central
conjugation. For $\chi\in\Hom(\OO,\C^\times)\cong(\C^\times)^2$ set
$$
                R_\chi=\operatorname{Ind}_{L}^{\Gamma_3}(\chi\circ\beta).
$$
The representations vary algebraically with $\chi$ and have rank
$81$. Their determinants are trivial. Indeed $\Gamma_3$ has finite
abelianization because $P_{H_3}$ is finite, so the determinant is
constant on the connected torus. At the trivial parameter it is the
sign character of a permutation action of a group of odd order.

For nontorsion $\chi$, the weight $\chi\circ\ell$ on $P$ has
stabilizer exactly $B_0$ by the bound above. The induced representation
is irreducible since its weight lines are distinct and permuted
transitively. The parameter map has finite fibres since the weight
multiset determines $\chi$ up to finitely many choices. Independent
direct sums of these families, padded by trivial summands, attain the
dimension bound also for $\mathrm{SL}_n$.

Finally, varying the marking transports $B_0Z_3/Z_3$ through all
Lagrangians of $\F_3^6$, since the mapping class group acts on
$H_3/Z_3=H_1(S_3;\F_3)$ through the full symplectic group.
The images of generic weight stabilizers in this abelian quotient
distinguish the resulting surfaces. Indeed two dense constructible images in the same irreducible surface would meet in a nonempty open set, which cannot consist of the images of the countably many torsion parameters. Their closures are components
by the dimension bound. There are
$\prod_{i=1}^3(3^i+1)=1120$ Lagrangians, as follows recursively
by counting pairs of a line and a Lagrangian containing it.
\end{proof}

\begin{remark}
In fact the normalization of the displayed surface is
$(\C^\times)^2/\mu_3$, where $\mu_3$ acts on characters by
precomposition with multiplication by $\zeta$ on $\OO$.
Two nontorsion parameters giving the same character must have weights
related by the normalizer of $B_0$, which is $B_0 Z_3$ by the
commutator pairing. Conversely a lift of $\zeta I$ conjugates
$\beta$ to $\zeta\beta$ since $\ell$ is $B_0$-invariant.
The parameter map is finite onto its image. For every $a\in\OO$
pick $p\in P$ with $\ell(p)=a$. Then $\chi(a)$ satisfies the
monic characteristic polynomial of $R_\chi(p)$. Taking
$a=\pm1,\pm\zeta$ proves integrality of the Laurent generators.
The normal quotient is therefore finite and birational over the surface.
\end{remark}

Pullback along $\pi_3\twoheadrightarrow\Gamma_3$ embeds these families
in the $\Delta$-fixed locus for the surface group. In the language of
isomonodromy, the same finite cover of moduli makes all their Betti
monodromy classes single-valued. The dimension formula concerns the
affine quotient. It gives a lower bound for the full fixed locus.

\clearpage
\begingroup
\raggedright
\IfFileExists{mcgsiam.bst}{\bibliographystyle{mcgsiam}}{\bibliographystyle{siam}}
\bibliography{biblio}
\endgroup
\end{document}